\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Arithmetic easiness II: integral rigidity of quantum groups},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Arithmetic easiness\\II: integral rigidity of quantum groups}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We classify the Hopf maps $R(S_M^+)\to R(S_N^+)$ over a commutative ring $R$ for $N\ge4$. For $N\ge5$ every action consists locally of natural blocks and fixed points. At $N=4$ additional blocks arise from powers of the Frobenius map in odd characteristic $p$. For $N=4\ (p)$ we realize their analogues on products of matrix algebras. We classify the forms, count maps of bounded degree and determine when local surjections imply a global surjection. We also recover Azumaya algebras with anti-automorphism from the Hopf algebras of bilinear forms.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Can an outer automorphism of $S_6$ come from the quantum permutation group $S_6^+$? An outer automorphism exchanges the classes of $(12)$ and $(12)(34)(56)$. We ask whether it lifts to a Hopf automorphism of $F(S_6^+)$ over a field $F$. Even in characteristic $2$ we can tell these classes apart. In the dual of the coefficient space of the magic matrix $u$, the differences $I-P_g$ for these $2$ permutations generate right ideals of dimensions $5$ and $11$. The difficulty is to recover this space once we forget $u$.

The same question arises in descent. After a suitable extension of scalars a finite \'etale algebra $A$ of rank $N$ becomes the algebra of functions on $N$ points. Over $F$ write $G=G^+(A)$ for the quantum automorphism group preserving the regular trace $Tr_{A/F}(a)=Tr(L_a)$, where $L_a(x)=ax$. Its coordinate algebra $F(G)$ is a form of $F(S_N^+)$. Can we recover $A$ from $F(G)$ as an abstract Hopf algebra? The questions in~\cite{OB} lead us to consider both the exceptional case $N=6$ and the passage from characteristic $0$ to arbitrary rings, where we may no longer divide by $N$.

For $N\ge4$ over a field of characteristic $0$ one can recover the multiplication using Mrozinski's reconstruction of measured algebras~\cite{p:mroz}, as explained in~\cite{series1}. The argument splits off the line of constants. We use the successive spaces of words in the coefficients instead. This lets us work over arbitrary commutative rings, including rings with nilpotents.

Let $R$ be a commutative ring with identity. The coordinate Hopf algebra $R(S_N^+)$ of the quantum permutation group is the universal unital $R$-algebra generated by a magic matrix $u=(u_{ij})$ of size $N$. Each row and column consists of pairwise orthogonal idempotents summing to $1$. The structure maps are
$$\Delta u_{ij}=\sum_a u_{ia}\otimes u_{aj},\qquad \varepsilon(u_{ij})=\delta_{ij},\qquad S(u_{ij})=u_{ji}$$
These formulas work integrally. The fundamental right comodule $A=R^N$ has coaction $\alpha(e_j)=\sum_i e_i\otimes u_{ij}$. Write $C_m$ for the span of words of length at most $m$ in $u$, including $1$. We set $C_{-1}=0$. The $C_m$ are subcoalgebras. Our automorphisms preserve the Hopf structure and fix the base ring. They are free to move the displayed generators.

{\samepage
\begin{introtheorem}
For $N\ge3$ the natural map of group functors over $\mathbb Z$
$$\underline{S_N}\to \underline{Aut}_{\rm Hopf}(\mathbb Z(S_N^+)), \qquad \sigma\to \big(u_{ij}\to u_{\sigma(i),\sigma(j)}\big)$$
is an isomorphism. The left side is the constant finite group scheme. In particular all automorphisms preserve every $C_m$.
\end{introtheorem}
\par}

Here an $R$-point of $\underline{S_N}$ is a locally constant map from $\operatorname{Spec}R$ to $S_N$. The notation in the formula is interpreted on the open and closed pieces where the map is constant.

Suppose now that we let $S_N^+$ act on $M$ points, where $M$ can be much larger than $N$. One solution is to leave some points fixed, group the others into blocks of size $N$ and act by the same magic matrix on each block. Is there any other way? For actions on classical compact spaces over $\mathbb C$, Freslon, Taipe and Wang~\cite{FTW} classified the actions, with the natural action as the only nontrivial ergodic one. For a finite set the block description follows in that setting. Over general rings the answer depends on whether $N=4$.

{\samepage
\begin{introtheorem}
Let $N\ge4$, $M\ge1$. For any commutative ring $R$ a Hopf map
$$R(S_M^+)\to R(S_N^+)$$
sends the fundamental matrix, after relabeling on open and closed pieces, to a direct sum of copies of $u$ and fixed points, with the following sole exception. At $N=4$ on a piece killed by an odd prime $p$, we can independently replace each copy of $u$ by the matrix obtained in the character basis of $\mathbb Z_2^2$ by raising each entry to a power $p^a$, $a\ge1$. All these choices give Hopf maps.
\end{introtheorem}
\par}

Why do these powers occur? Over $\mathbb Z[1/2]$ the algebra of $S_4^+$ is a $2$-cocycle twist of the coordinate algebra of $PGL_2$, as in~\cite{four} over $\mathbb C$. At an odd prime $p$ the relative Frobenius map of $PGL_2$ fixes the Klein group and the signs of the cocycle. Its iterates give exactly the extra blocks, up to relabeling.

The corresponding endomorphisms of $S_4^+$ restrict to the identity on $S_4$. To detect their degree we let the pairs $(12)$ and $(34)$ move by $2$ independent idempotents which do not commute. The resulting quotient measures the exact word degree of any finite dimensional coaction. For $N\ge5$ a second test, using a permutation moving $5$ letters, rules out every degree above $1$ for actions on finite sets.

What becomes of the extra actions when $N>4$? In characteristic $3$ the action of degree $3$ on $4$ points has a counterpart for $S_7^+$ on $7$ copies of $M_4(F)$. The classical subgroup permutes the $7$ factors, while the quantum group does not preserve the center. More generally, when $N=4\ (p)$, the powers of the Frobenius map give actions on products of $N$ matrix algebras. The matrix size is one exactly at $N=4$.

A form over $R$ means a Hopf algebra isomorphic to $R(S_N^+)$ after a faithfully flat base change. For a finite \'etale $R$-algebra $A$ of rank $N$ put $G_A=G^+(A)$. We obtain $R(G_A)$ by splitting $A$ and descending $R(S_N^+)$ by relabeling the idempotents. The coaction preserves the multiplication, the unit and the regular trace $Tr_{A/R}$. We use this trace without dividing by $N$.

{\samepage
\begin{introtheorem}\label{form:B}
For $N\ge3$, $A\to R(G_A)$ is an equivalence from the groupoid of rank $N$ finite \'etale algebras to the groupoid of fpqc forms of $R(S_N^+)$, compatible with every base change. The groupoid arrows on both sides are isomorphisms. Over a Dedekind domain a generic form admits an extension as such a form if and only if the corresponding \'etale algebra is unramified at every closed point.
\end{introtheorem}
\par}

For descent to work over a ring we have to control even changes of generators involving nilpotent coefficients. The word filtration lets us test a degree bound one residue field at a time.

{\samepage
\begin{introtheorem}
Suppose $N\ge4$ and put $A=R^N$. The finite free algebras $D_m=C_m^\vee$ admit a split heredity chain, with the kernel of each surjection $D_m\to D_{m-1}$ generated by an idempotent of rank $1$ on $A^{\otimes m}$. An $R(S_N^+)$-comodule of finite type over $R$ has coaction in word degree at most $d$ if and only if this is true over the residue field of every maximal ideal. The degree bound defines an open locus, which is also closed for finite projective modules.
\end{introtheorem}
\par}

A Hopf $*$-algebra over $\mathbb C$ need not come from a compact quantum group. For instance, on $\mathbb C(S_N^+)$ we can put $u_{ij}^{*_\sigma}=u_{\sigma(i),\sigma(j)}$ for any $\sigma\in S_N$ with $\sigma^2=1$. The usual star corresponds to $\sigma=1$. By a CQG algebra we mean the polynomial Hopf $*$-algebra of a compact quantum group. A universal compact quotient is a surjective Hopf $*$-map to a CQG algebra through which every Hopf $*$-map to a CQG algebra factors uniquely. On the quantum group side this gives the largest compact quantum subgroup.

{\samepage
\begin{introtheorem}
Let $N\ge3$. Every Hopf star on $\mathbb C(S_N^+)$ is given by $u_{ij}^*=u_{\sigma(i),\sigma(j)}$ for some $\sigma\in S_N$ with $\sigma^2=1$. The isomorphism class is determined exactly by the number $s$ of $2$-cycles of $\sigma$. With $f=N-2s$, the universal compact quotient is the Hopf algebra free product
$$\mathbb C(S_f^+)*\mathbb C(H_s^+)$$
where $H_s^+$ is the free hyperoctahedral group and empty factors are omitted. The supremum of the operator norms over all bounded unital $*$-representations is finite on every element exactly when $s\le1$.
\end{introtheorem}
\par}

We also treat semilinear stars on the forms, Haar signatures in all degrees, and the simultaneous constraints from several involutions. For the latter we use a finite group of permutations and allow arbitrary stabilizers.

What happens for the free orthogonal quantum group $O_N^+$? The same method applies, with a different automorphism group. For an Azumaya $R$-algebra $A$ with an $R$-linear anti-automorphism $\tau$, let $B(A,\tau)$ be the universal Hopf algebra coacting on the module $A$ by maps commuting with right multiplication and preserving the pairing $(x,y)\to\tau(x)y$. For $M_N(R)$ with transpose this gives $B(I_N)=R(O_N^+)$.

{\samepage
\begin{introtheorem}
For Azumaya pairs of degrees at least $2$, $(A,\tau)\to B(A,\tau)$ is fully faithful on isomorphisms over every commutative ring. It identifies fpqc forms of the pair with fpqc forms of the Hopf algebra, compatibly with change of base. In particular the Hopf automorphism sheaf of $B(I_N)$ is the projective similitude group of the symmetric dot product, and its forms correspond to pairs locally isomorphic in this topology to $(M_N,{}^t)$.
\end{introtheorem}
\par}

We also determine the semilinear stars and the existence of a universal compact quotient for every real form of $O_N^+$. The noncompact cases behave differently from quantum permutations. Bichon's field results~\cite{bic} give the characteristic-zero isomorphism and complex star descriptions. The matrix presentation for nonsplit orthogonal forms over characteristic-zero fields is~\cite{GL}. Here we allow arbitrary residue characteristics, nilpotents and anti-automorphisms of unrestricted order.

Consider now the forms of $S_N^+$ over a global field $F$. Here local means over the completions $F_v$.

{\samepage
\begin{introtheorem}
Let $F$ be a global field. For $3\le N\le5$ any $2$ forms of $F(S_N^+)$ isomorphic at almost all places are isomorphic over $F$. For each $N\ge6$ there are forms isomorphic at every place but distinct globally, in every characteristic.
\end{introtheorem}
\par}

For a finite \'etale algebra $A$ put
$$\mathcal D_F(A)=\{0\}\cup\{d\ge1:\text{there is a unital $F$-algebra map }A\to M_d(F)\}$$
This is an invariant of $F(G_A)$ by Theorem~\ref{form:B}. It records the dimensions of $A$-modules. The Hopf algebra itself has a counit and admits modules in every positive dimension.

{\samepage
\begin{introtheorem}
Let $F$ be any global field and $S_1,\ldots,S_k$ be nonzero additive submonoids of $\mathbb N_0$, $k\ge1$, all contained in an additive submonoid $T$. For every sufficiently large $N$ divisible by all $\gcd(S_i)$ there exist rank $N$ finite \'etale algebras $A_i$ such that all $F(G_{A_i})$ are mutually isomorphic at every completion and
$$\mathcal D_F(A_i)=S_i,\qquad \bigcap_v\mathcal D_{F_v}(A_i\otimes_F F_v)=T$$
At any prescribed finite set of nonarchimedean places the local monoids can simultaneously be prescribed as arbitrary $T_v\supset T$, common to all $i$.
\end{introtheorem}
\par}

The divisibility condition is necessary since the regular representation gives $N\in S_i$. Each prescribed local monoid can even be realized on a set of positive Dirichlet density.

Wang introduced $S_N^+$ in the compact setting~\cite{wan}. Bichon treated the algebraic formulation over general fields~\cite{bi3}. J\'oziak dealt with compact automorphisms at $N=4$~\cite{joziak}.

For $N\ge4$ the split automorphism calculation in characteristic $0$ is a consequence of Mrozinski's reconstruction. The characteristic $0$ classification requested in Question 8.4 of~\cite{OB}, including the distinction between twin sextics, was given in~\cite{GL} by an argument with the permutation representation. Over general rings the decomposition of this representation into the constants and their complement can fail. Proposition 10.2 of~\cite{GL} already gives canonical word reversal and the positivity criterion for its star on a real form after complexification. Our compact quotient result concerns all maps into compact targets, including those defined on a nonpositive source. Bichon's algebraic coaction theorem~\cite{bi3} supplies the magic relations. The further passage to self-adjoint coefficients uses the unitarizability theorem of Dijkhuizen and Koornwinder~\cite{dko}. We use Bichon's free wreath product~\cite{formWr} and the hyperoctahedral presentation in~\cite{formBBC}. For integral freeness, modular simple objects and the monoidal equivalence for ranks equal in the base field we use~\cite{mod}. We give a short derivation of the word layers from the complex fusion rule~\cite{banica}, together with the elementary word argument of~\cite{mod}. We then use the multiplication in the dual layers to identify the word filtration intrinsically. Our focus is the automorphism functor over arbitrary bases, its descent and the resulting involutions.

The paper is organized as follows. Section 1 introduces the filtration, and Sections 2-4 develop the word coalgebras and detect the degree using $2$ swaps. Sections 5 and 6 classify finite actions and give the rigidity and descent theorems. In Sections 7 and 8 we treat involutions and compact quotients. Sections 9 and 10 study the corresponding questions for bilinear forms. Section 11 compares local and global permutation forms, and Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Magic matrices and word degree}

We define $S_N^+$ over any commutative ring $R$ with identity. The algebra of functions on $N$ points is $A=R^N$ with basis $e_1,\ldots,e_N$ and pointwise multiplication $e_i e_j=\delta_{ij}e_i$. A right coaction is specified by a matrix $u$ through
$$\alpha(e_j)=\sum_i e_i\otimes u_{ij},\qquad \Delta(u_{ij})=\sum_a u_{ia}\otimes u_{aj},\qquad \varepsilon(u_{ij})=\delta_{ij}$$
The regular trace $Tr_{A/R}(x)=Tr(L_x)$, with $L_x(y)=xy$, is the sum of the coordinates. Its pairing has matrix $I_N$ even at primes dividing $N$. In particular preservation of this trace makes sense without a normalization.

{\samepage
\begin{definition}
A magic matrix over a unital $R$-algebra has pairwise orthogonal idempotents in each row and each column, with all row and column sums equal to $1$. The coordinate Hopf algebra $R(S_N^+)$ is the universal algebra generated by such a matrix of size $N$, with the coproduct and counit above and $S(u_{ij})=u_{ji}$. Put $C_{-1}=0$ and let $C_m$ be the span of the words of length at most $m$ in the entries of $u$, including $1$.
\end{definition}
\par}

The product of $2$ magic matrices whose entries commute across the $2$ factors is again magic. This gives the coproduct, and the identities $u^tu=uu^t=I_N$ give the antipode. Each $C_m$ is stable under coproduct in the sense that the coproduct of a word is a sum of tensors of words of the same length. To view these spaces as subcoalgebras over every base we need module splittings. We write $D_m=C_m^\vee$ for the dual with convolution product.

For example, write $\xi=\sum_i e_i$. The matrices of permutations preserve $\xi$ and the regular trace. Over a field of characteristic dividing $N$, any linear functional invariant under all permutations is a multiple of that trace, hence vanishes on $\xi$. Thus there can be no equivariant retraction onto the constant line for the quantum permutation coaction either.

There is a second difficulty over a ring. For example, take $R=F[t]/(t^2)$ with $F$ a field. Reduction modulo $t$ cannot detect a change of generators by $t$ times words of higher degree. For an idempotent matrix $E$ the situation is different. If $E$ vanishes modulo $t$, write $E=tD$. Then
$$E=E^2=t^2D^2=0$$
so reduction detects the vanishing of $E$. This suggests looking for idempotents that detect the degree.

\section{Integral word coalgebras}
\label{form:words}

Assume $N\ge4$ in the word filtration argument. Write
$$Q=\mathbb Z\langle x_1,\ldots,x_N\rangle/ \left(\sum_i x_i, x_1^2,\ldots,x_N^2\right)$$
for the graded algebra of words and define the integers $h_m$ by
$$h_0=1,\quad h_1=N-1,\quad h_{m+1}=(N-2)h_m-h_{m-1}\quad(m\ge1)$$
Let $Q_m$ denote the homogeneous part of degree $m$. For a word $I$ put $x_I=x_{i_1}\ldots x_{i_m}$ and use $u_{IJ}=u_{i_1j_1}\ldots u_{i_mj_m}$.

{\samepage
\begin{lemma}\label{form:wordlemma}
The group $Q_m$ is free of rank $h_m$. Over $\mathbb Z$ the map
$$Q_m\otimes Q_m\to C_m/C_{m-1}, \qquad x_I\otimes x_J\to [u_{IJ}]$$
is an isomorphism. The word filtration splits as a filtration of abelian groups. Over every $R$ the layers and inclusions are obtained by scalar extension.
\end{lemma}
\par}

\begin{proof}
For the first assertion we include the argument of~\cite{mod}. Work first over any field. Put $W_{i,m}=x_iQ_{m-1}$ and $W_{i,0}=0$, using the same letters for scalar extensions. Present words by their first letter. The relations in the remaining letters, the initial squares, and the initial sum, in this order, give
$$Q_m=\operatorname{coker}\left( Q_{m-1}\to\bigoplus_i Q_{m-1}/W_{i,m-1} \right),\quad v\to(v+W_{i,m-1})_i$$
Inductively, any $2$ distinct $W_{i,m-1}$ intersect in zero. A diagonal image supported on at most $2$ coordinates therefore has preimage zero, since there are at least $2$ other coordinates. This proves injectivity and also embeds each pair of summands jointly in $Q_m$, giving the induction. Writing $q_m=\dim Q_m$, $w_m=\dim W_{i,m}$, we have $w_m=q_{m-1}-w_{m-1}$ and $q_m=Nw_m-q_{m-1}$. Elimination gives $q_m=h_m$. Constancy over $\mathbb Q$ and all prime fields proves integral freeness by the structure theorem for finitely generated abelian groups.

The map in the statement is surjective. A sum over one letter in either index deletes that position by a row or column sum. An adjacent repeat in one index reduces the length by idempotence or gives zero by orthogonality. Both relations thus vanish in the quotient.

For a lower bound map $\mathbb C(S_N^+)$ to the polynomial Hopf algebra of Wang's compact quantum group $S_N^+$. The latter is generated by a magic matrix, so this map exists without any prior injectivity assertion. By~\cite{banica} the fundamental representation is $1\oplus r_1$ and $r_1\otimes r_j=r_{j-1}\oplus r_j\oplus r_{j+1}$ for $j\ge1$, with $r_0=1$. In particular $\dim r_m=h_m$ and $r_m$ first occurs at level $m$. Distinct irreducibles have linearly independent coefficient coalgebras of dimensions $(\dim r_j)^2$ by Peter-Weyl theory. Hence the image layer has dimension $h_m^2$. This is already the rank of the source of the surjection. Its integral kernel is a subgroup of a free abelian group of rank $0$, and vanishes. Each successive free quotient splits additively. Taking the union gives a splitting of the whole module, so arbitrary scalar extension preserves the asserted filtration.
\end{proof}

In particular, $C_1$ has rank $1+(N-1)^2$. When $N=4$ the recurrence gives $h_m=2m+1$, so $C_m$ has rank $(m+1)(2m+1)(2m+3)/3$. These ranks remain unchanged on passing to any residue field.

\section{Idempotents in the dual layers}

Keep $N\ge4$. Write $V_m=A^{\otimes m}$ and $K_m=Q_m^\vee\subset V_m$ using the standard word pairing. Inclusions $\subset$ allow equality. We henceforth extend scalars to $R$. The quotient $V_m\to Q_m$ splits as a map of modules. The matrix of the action of $f\in D_m$ on $V_m$ is $(f(u_{IJ}))_{IJ}$. Its entries determine $f$, since summing over indices expresses shorter words as linear combinations of words of length exactly $m$. The coproduct makes this a faithful algebra representation. Write $J_m=\ker(D_m\to D_{m-1})$ for $m\ge1$.

{\samepage
\begin{proposition}\label{form:ideal}
For each $m\ge1$ there is an integral idempotent $e_m\in J_m$ of matrix rank $1$ on $V_m$, with
$$e_mD_me_m=Re_m,\qquad D_me_m\otimes_R e_mD_m\xrightarrow[\ \ ]{\ \sim\ }J_m$$
by multiplication. In particular $J_m^2=J_m$, and $J_m$ is projective as a left and as a right $D_m$-module.
\end{proposition}
\par}

\begin{proof}
By Lemma~\ref{form:wordlemma}, $J_m$ consists of sums of matrices $xy^t$, $x,y\in K_m$, with the underlying module $K_m\otimes_R K_m$. To produce an integral pair with scalar product one, take the $2$ alternating tensors of length $m$ used in~\cite{mod},
$$
\begin{aligned}
a&=(e_1-e_2)\otimes(e_3-e_4)\otimes(e_1-e_2)\otimes\ldots ,\\
b&=(e_1-e_3)\otimes(e_2-e_4)\otimes(e_1-e_3)\otimes\ldots
\end{aligned}
$$
Here the second factors in the $2$ tensors have scalar product one, as do the first factors. Each letter has coordinate sum $0$ and neighboring letters have disjoint supports. Hence both tensors annihilate all word relations and $b^t a=1$. Set $e_m=ab^t$. We have
$$D_me_m=J_me_m=\{xb^t:x\in K_m\},\qquad e_mD_m=e_mJ_m=\{ay^t:y\in K_m\}$$
Indeed $e_m$ is idempotent in the $2$-sided ideal $J_m$, and multiplying rank-one matrices gives the displayed descriptions. Their product identifies $x\otimes y$ with $xy^t$, proving the isomorphism. The corner is scalar. Since $K_m$ is free, $J_m$ is a finite direct sum of copies of $D_me_m$ on the left, and analogously on the right.
\end{proof}

The terminology of split heredity chains comes from the work of Cline, Parshall and Scott~\cite{cps}. Here we mean the kernels in the sequence of surjections $D_m\to D_{m-1}\to\ldots \to D_0=R$, ending with $R\to0$. They are generated by idempotents with scalar corners, the multiplication maps above are isomorphisms and all quotients are finite free over the base. This explicit formulation avoids any Noetherian convention about the term.

\section{Detecting the word degree}

For $N\ge4$ the idempotent in the top layer lets us lower a bound on the word degree $1$ step at a time.

{\samepage
\begin{proposition}\label{form:residue}
Let $M$ be an $R(S_N^+)$-comodule, finitely generated as an $R$-module, and let $d\ge0$. Then the coaction factors through $M\otimes C_d$ if and only if the same holds after extension to $\kappa(\mathfrak p)$ for every maximal ideal $\mathfrak p$ of $R$.
\end{proposition}
\par}

\begin{proof}
A finite generating set gives some common bound $m$ for the words in the coaction. Suppose $m>d$. The action of $e_m$ on $M$ is idempotent. Its image is a finitely generated summand and commutes with base change. All maximal fibers of this summand vanish by assumption, so it is zero by Nakayama's lemma. Proposition~\ref{form:ideal} gives $J_mM=0$. The action thus factors through $D_{m-1}$, equivalently the coaction lands in $M\otimes C_{m-1}$ by finite free duality. Iterate down to $d$. The converse follows by base change.
\end{proof}

The argument uses the image of an idempotent because testing the vanishing of a general matrix on residue fields would miss nilpotent entries.

{\samepage
\begin{proposition}[The degree locus]\label{form:locus}
Let $M$ be a comodule of finite type over the base, and fix $d\ge0$. The locus in $\operatorname{Spec}R$ where the fiber has word degree at most $d$ is open. For a finite projective module it is open and closed. A base change has degree at most $d$ precisely when its map on spectra factors through this open subscheme.
\end{proposition}
\par}

\begin{proof}
Begin with the whole spectrum and a bound $m$ as above. For $m>d$ the locus where the degree drops by at least $1$ is the complement of the support of $e_m M$, by the proof of Proposition~\ref{form:residue}. The support of a finite module is closed, and the support of a finite projective module is also open by local constancy of rank. On this locus the coaction itself drops one step. Repeat on affine open subsets until reaching $d$. Fiber degrees are unchanged by extension of the residue field, since factorization into the filtration is detected by a linear map to the quotient. Proposition~\ref{form:residue} on the changed base gives the assertion for arbitrary base changes.
\end{proof}

For example, over $F[t]$ for a field $F$ the comodule $A/tA$ has degree at most $0$ precisely on $D(t)$, where its fibers vanish. Thus closedness can fail without projectivity.

Over a field, the same idempotents pick out the new simple constituent at each step of the filtration.

{\samepage
\begin{proposition}\label{form:triangular}
Over any field $F$, exactly one simple comodule $L_m$ first occurs in degree $m$ for each $m\ge0$. We have
$$[A^{\otimes m}]=[L_m]+\sum_{0\le j<m}a_{mj}[L_j], \qquad a_{mj}\in\mathbb Z_{\ge0}$$
Thus the Grothendieck ring of finite-dimensional comodules is $\mathbb Z[t]$, with $t=[A]$. A comodule has degree at most $d$ exactly when all its simple constituents do.
\end{proposition}
\par}

\begin{proof}
At degree $0$ we have $L_0=F$. At each subsequent level the category of $C_m$-comodules is the category of $D_m$-modules. Its simples killed by $J_m$ are exactly those from $D_{m-1}$. For brevity set $D=D_m$, $e=e_m$. A simple module $L$ on which $J_m$ acts nontrivially has $eL\ne0$, and any nonzero $v\in eL$ induces a surjection $De\to L$, $ze\to zv$. Each proper submodule $U$ of $De$ satisfies $eU=0$, since otherwise $eDe=Fe$ gives $e\in U$. The sum of all such submodules is still killed by $e$ and is proper. Hence $De$ has a unique simple quotient $L_m$, with $\dim eL_m=1$. The exact functor $M\to eM$ counts the multiplicity of $L_m$ by dimension. This multiplicity is one on $V_m$ by construction. It is zero precisely when $M$ comes from $D_{m-1}$. Repeatedly applying this criterion gives the last assertion. Every finite-dimensional comodule has some finite degree, so the triangular formula identifies the powers of $t$ with a unitriangular integral change of basis from the simple classes.
\end{proof}

An automorphism of the Hopf algebra must act on this polynomial ring while preserving both dimensions and classes of actual comodules.

{\samepage
\begin{proposition}\label{form:field}
Every Hopf automorphism over a field preserves $C_1$.
\end{proposition}
\par}

\begin{proof}
Corestriction induces an exact tensor autoequivalence. Any automorphism of $\mathbb Z[t]$ sends $t$ to $\pm t+b$ with $b\in\mathbb Z$, by comparison of degrees and leading terms with the inverse. The negative sign would give coefficient $-1$ at $[L_1]$ in the class of an actual comodule. The positive sign forces $b=0$ by ordinary vector-space dimension, valued in $\mathbb Z$ even in positive characteristic. Thus the transported $A$ has the same composition factors as $A$. Proposition~\ref{form:triangular} shows its coefficients have degree at most $1$. Apply the same argument to the inverse.
\end{proof}

For a general Hopf map the polynomial argument with an inverse is no longer available. We determine the degree of a coaction by letting just $2$ disjoint pairs of points move. In particular we need to see the degree before taking a classical quotient. Evaluating at permutations alone would kill all commutators.

For this purpose consider the Hopf algebra
$$D=R\langle p,q\rangle/(p^2-p,q^2-q)$$
where $p,q$ are the indicators of the nonidentity element in $2$ copies of the function algebra of $\mathbb Z_2$. Thus $\varepsilon(p)=0$, $S(p)=p$ and
$$\Delta p=p\otimes1+1\otimes p-2p\otimes p$$
with the same formulas for $q$. Put
$$B(p)=\begin{pmatrix}1-p&p\\p&1-p\end{pmatrix},\qquad \pi(u)={diag}(B(p),B(q),I_{N-4})$$
This specifies a Hopf quotient $\pi:R(S_N^+)\to D$. In $D$ we use the degree given by the length of alternating words in $p,q$, with $1$ in degree $0$. These words are a basis over every ring. Indeed collapsing each run of equal letters to a single letter gives the unique reduction, and reducing a word before concatenation leaves the final reduction unchanged.

{\samepage
\begin{proposition}\label{form:swapdegree}
For $N\ge4$ and any finite type comodule over $R(S_N^+)$ the word degree of the coaction equals its degree after applying $\pi$. Equivalently, for each $d\ge0$ we can test the bound $d$ using this single quotient.
\end{proposition}
\par}

\begin{proof}
A bound before restriction is also a bound afterwards. Suppose that the original coaction has degree at most $m$, with $m\ge1$. On $C_m$ extract after restriction the coefficient of the word $pqp\ldots$ of length $m$, starting with $p$. In the representation of $D_m$ on $V_m$, this functional has matrix
$$(-1)^m aa^t,\qquad a=(e_1-e_2)\otimes(e_3-e_4)\otimes(e_1-e_2)\otimes\ldots$$
Indeed at the first place the matrix of coefficients of $p$ is $-(e_1-e_2)(e_1-e_2)^t$, and at the second place we need the corresponding coefficient of $q$. Only choices of length $m$ in the specified order contribute.

Let $b$ be the other alternating tensor in Proposition~\ref{form:ideal}. Multiplication of $aa^t$ on the right by $bb^t\in J_m$ gives $ab^t=e_m$ since $a^tb=1$. If the restricted degree is at most $m-1$, the coefficient functional annihilates the comodule, and so does $e_m$. Hence $J_m$ annihilates it. This lowers the original bound by one as well. Iteration proves the result.
\end{proof}

For example, even when $a^ta=0$ in the residue field, the rank-one matrix $aa^t$ still generates the ideal. In characteristic $2$ this gives a degree test with $2$ primitive indicators, since $\Delta p=p\otimes1+1\otimes p$ and likewise for $q$.

We now restrict a magic corepresentation $v$ of size $M$. By this we mean a magic matrix satisfying the coproduct and counit formulas of Section 1. Its classical restriction defines an action of $S_N$ on the $M$ points. Take the base to be a field $F$ and write $D$ for the algebra above over $F$.

{\samepage
\begin{lemma}\label{form:swappairs}
Any magic corepresentation over $D$ is, up to simultaneous permutation of rows and columns, a direct sum of fixed points and matrices $B(h)$, with $h\ne0$ an idempotent satisfying
$$\Delta h=h\otimes1+1\otimes h-2h\otimes h,\qquad \varepsilon(h)=0$$
In characteristic $2$ the only possibilities are $p,q$. In every other characteristic put $a=1-2p$, $b=1-2q$. Then $1-2h$ can be any alternating word of odd length in $a,b$.
\end{lemma}
\par}

\begin{proof}
First represent $D$ in $M_2(F[t])$ by
$$p\to\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad q\to\begin{pmatrix}t&1\\t(1-t)&1-t\end{pmatrix}$$
Both matrices are idempotents. To check injectivity, the element $z=1-p-q+pq+qp$ commutes with $p,q$ and maps to $tI$. The relations $pqp=zp$, $qpq=zq$ and $qp=z-1+p+q-pq$ reduce all words to the $F[z]$-span of $1,p,q,pq$. The images of these $4$ elements are linearly independent over $F(t)$. Read first the lower left entry, then the upper right, then the diagonal. Thus the representation is faithful.

A row of a magic matrix over $D$ consequently contains at most $2$ nonzero entries, since nonzero mutually orthogonal idempotents in dimension $2$ have independent ranges. The diagonal entry is nonzero by the counit. The support is symmetric since $S(v_{ij})=v_{ji}$ and $S^2=id$. Each vertex thus has at most one neighbor off the diagonal. The sums in the $2$ rows and columns of a pair give the matrix $B(h)$, and the corepresentation identities give exactly the formulas stated.

In characteristic $2$ suppose $h$ has degree $m\ge2$. For $m$ even, the squares of the $2$ alternating words of length $m$ are the $2$ alternating words of length $2m$, while their mixed products are shorter. Thus $h^2=h$ is impossible. For $m$ odd consider the terms of bidegree $(1,m-1)$ in the coproduct of $h$. In a word beginning and ending with $p$, taking out the first or the last $p$ gives $p$ tensored with the $2$ distinct alternating words of length $m-1$. Removing any interior letter creates a repeat and drops the degree. A word beginning and ending with $q$ similarly gives only $q$ in the first position. No lower terms can contribute, since both generators are primitive. Primitivity of $h$ now forces both leading coefficients to vanish. We are left with $h=\alpha p+\beta q$ by the counit. Squaring gives $\alpha\beta=0$ and $\alpha^2=\alpha,\ \beta^2=\beta$.

In the other characteristics the change of variables identifies $D$ with the group algebra of $\Gamma=\mathbb Z_2*\mathbb Z_2$ with generators $a,b$. The element $1-2h$ is group-like and has square $1$. A group-like element is a single group element, by comparison of the coefficients in the coproduct. A nonempty even alternating word has infinite order, and every odd alternating word is its own inverse. Conversely each such word gives the required $h$ by the inverse change of variables.
\end{proof}

For any such doublet, the classical swap $(12)$ is obtained by evaluating $p=1,q=0$ and the swap $(34)$ by evaluating $p=0,q=1$. Exactly one of them interchanges the $2$ points. This follows at once in characteristic $2$. Otherwise, in any odd word precisely one of the letters occurs an odd number of times.

{\samepage
\begin{lemma}\label{form:starsupport}
For $N\ge4$, in the classical restriction of a magic corepresentation of $F(S_N^+)$, all the orbits are singletons or copies of the natural $S_N$-set of size $N$.
\end{lemma}
\par}

\begin{proof}
The preceding argument shows that disjoint transpositions have disjoint supports in this action, by conjugating the pair $(12),(34)$. Fix a point $x$ of the action. On $\{1,\ldots,N\}$ declare distinct $i,j$ equivalent if $(ij)$ fixes $x$. This gives an equivalence relation by the conjugation rule for transpositions. The transpositions moving $x$ are exactly the edges between different classes. These edges must meet pairwise.

If a largest class has size between $2$ and $N-2$, choose $2$ points in it and $2$ outside. Joining them in pairs contradicts the preceding condition. All singleton classes are impossible for the same reason. A single class gives a fixed point. In the remaining case the class sizes are $N-1,1$. The stabilizer of $x$ preserves the classes and contains the full symmetric group on the large class. It is therefore a natural point stabilizer, as claimed.
\end{proof}

Counting the orbits of size $N$ also counts the doublets of the restricted magic matrix. Each such orbit contributes one pair for each of the $2$ transpositions. In characteristic $2$, Lemma~\ref{form:swappairs} and Proposition~\ref{form:swapdegree} already bound the degree by $1$. In the other characteristics the alternating words could still be arbitrarily long. Here $5$ letters suffice to test their lengths.

{\samepage
\begin{proposition}\label{form:five}
Suppose $N\ge5$ over any field $F$, or $N=4$ and the characteristic is $0$ or $2$. Every magic corepresentation of $F(S_N^+)$ has word degree at most $1$.
\end{proposition}
\par}

\begin{proof}
We have just proved the assertion in characteristic $2$. In the other cases let $P\in\mathbb Z[t]$ be the class of the given corepresentation of size $M$ in Proposition~\ref{form:triangular}. Restriction to $D=F[\Gamma]$ amounts to a grading by $\Gamma$. Indeed extracting the coefficient of each group element in a coaction gives mutually orthogonal projections summing to the identity, by coassociativity and the counit. The dimensions of the components add in exact sequences and multiply by the group ring rule for tensor products. In particular the class of the restriction is
$$P(N-2+a+b)\in\mathbb Z[\Gamma]$$
since the natural coaction has $N-2$ trivial lines and one line each of grades $a,b$. The coefficients in this formula are integers even when the field has positive characteristic.

Define $T_0=2$, $T_1=x$ and $T_{j+1}=xT_j-T_{j-1}$ for $j\ge1$. For $j\ge1$ the value $T_j(a+b)$ is the sum of the $2$ alternating words of length $j$. This follows by cancellation of the first letter. Each doublet of Lemma~\ref{form:swappairs} contributes one trivial grade and one odd alternating word, by passing to the sum and difference of its basis vectors. Interchanging $a,b$ leaves the class unchanged. Since the sums of words of distinct lengths are independent, and $T_j$ is monic for $j\ge1$, we obtain the polynomial identity
$$P(N-2+x)=c+\sum_{j\ {\rm odd}}c_j T_j(x),\qquad c_j\ge0$$
Here $c$ is the multiplicity of the trivial grade. If there are $r$ natural orbits in Lemma~\ref{form:starsupport}, we have $2r$ doublets, so $c=M-2r$ and $\sum_j c_j=r$.

For $N\ge5$ choose a permutation $g$ moving exactly $5$ letters and of order prime to the characteristic. A $5$-cycle works except in characteristic $5$, when we take $(12)(345)$. We claim that
$$P(N-5)=M-5r$$
To see this in positive characteristic, extend the field to split the roots of unity of order dividing the order of $g$. Match a primitive root with a complex one of the same order, and sum the corresponding complex lifts of the eigenvalues with multiplicity. This operation is additive on exact sequences and multiplicative on tensor products. For a permutation it counts fixed points since the roots from each cycle of length greater than one sum to zero. Apply it first to the natural coaction, then to the given one, using Lemma~\ref{form:starsupport}. The same argument works in characteristic $0$.

Now evaluate the polynomial identity at $x=-3$. Since $T_j$ is odd for $j$ odd, this gives
$$\sum_{j\ {\rm odd}} c_j\big(T_j(3)-3\big)=0$$
But $T_1(3)=3$ and the recursion at $3$ gives a strictly increasing sequence, starting with $2,3,7,18$. Only words of length $1$ can occur. The restricted coefficients therefore have degree at most $1$ and Proposition~\ref{form:swapdegree} applies.

For $N=4$ in characteristic $0$ we can work over $\mathbb C$. Indeed the finitely many coefficients of expressions for the entries in an integral basis of the word space are defined over a finitely generated field over $\mathbb Q$, which embeds in $\mathbb C$. The corepresentation identities descend to this field, and membership in $C_1$ can be checked after extension. By the complex fusion rule of Lemma~\ref{form:wordlemma}, the simple classes have polynomials $P_0=1$, $P_1=t-1$ and $P_{m+1}=(t-2)P_m-P_{m-1}$. Substitution gives
$$P_m(2+a+b)=1+\sum_{j=1}^m T_j(a+b)$$
by induction. For $m\ge2$ this contains the word $ab$, impossible for a direct sum of the doublets and singletons above. The coefficients add without cancellation, so only the first $2$ simple classes occur. Proposition~\ref{form:triangular} finishes the proof.
\end{proof}

The value $-3$ in this argument corresponds to the difference between the $N-2$ fixed letters of one transposition and the $N-5$ fixed letters of $g$. At $-2$ all odd polynomials $T_j$ have value $-2$. Thus the information from permutations on $4$ letters alone would miss the strict inequality.

\section{Rigidity and finite actions}

The abelianization is $R^{S_N}$. Indeed in the commutative quotient the products $p_g=\prod_j u_{g(j),j}$ are orthogonal idempotents summing to one, by expanding the product of column sums and using the row relations. Each generator is the sum over permutations taking $j$ to $i$. Evaluation at permutation matrices proves independence. This also identifies the Hopf structure with the coordinate algebra of the constant group.

{\samepage
\begin{lemma}\label{form:ab}
For $N\ge4$ and every $R$, the restriction $C_1\to R^{S_N}$ is a split injection of modules. Its dual image in ${End}_R(A)$ is
$$D_1=\operatorname{span}_R\{P_g:g\in S_N\} =R I\oplus\operatorname{span}_R\{xy^t:x,y\in Z\},\qquad Z=\ker\Big( A\xrightarrow{\sum} R\Big)$$
where $P_g e_j=e_{g(j)}$.
\end{lemma}
\par}

\begin{proof}
Differences of permutation matrices include every rectangle $(e_i-e_N)(e_j-e_N)^t$ for $i,j<N$. Choose a permutation taking $j,N$ to $i,N$ and subtract the matrix obtained by swapping these images. The rectangles are a basis for all matrices with row and column sums zero, as their upper left blocks are matrix units and the remaining entries are forced by the sums. Together with $I$ they span precisely the matrices with all row and column sums equal to a common scalar. Every functional on $C_1$ gives such a matrix by applying it to $u$ and using the sums. Conversely the matrices just constructed come from evaluation functionals. Thus the dual map is surjective and splits by freeness of $D_1$.
\end{proof}

We can now recognize transpositions in $S_N$ by the dimensions of right ideals in the dual algebra.

{\samepage
\begin{lemma}\label{form:trans}
A nonidentity involution $g\in S_N$ is a transposition if and only if
$$\dim (I-P_g)D_1=N-1$$
over the given field $F$, of arbitrary characteristic.
\end{lemma}
\par}

\begin{proof}
Write $T=I-P_g$. If $g$ has $r$ disjoint transpositions, $\operatorname{rank}T=r$ in every characteristic, since each swapped pair contributes one independent difference. Set $s=\dim TZ$. By Lemma~\ref{form:ab},
$$TD_1=FT+\operatorname{span}\{xy^t:x\in TZ,\ y\in Z\}$$
The second summand has dimension $s(N-1)$. If $g$ fixes a point then $TZ=TA$, by subtracting a multiple of the corresponding basis vector from any input. In this case $s=r$ and $T$ belongs to that second summand, since its image lies in $TZ$ and it kills the all-ones vector. In general $s\ge r-1$. If $s=r-1$ then $T$ lies outside the second summand by its image, so the dimension is $s(N-1)+1$. Thus $r=1$ gives exactly $N-1$, and every $r\ge2$ gives strictly more.
\end{proof}

The field test identifies the first layer, and the classical quotient determines the action on that layer.

{\samepage
\begin{theorem}\label{form:rigidbody}
For $N\ge3$, every Hopf automorphism of $R(S_N^+)$ is uniquely of the form $u_{ij}\to u_{\sigma(i),\sigma(j)}$ for a locally constant $\sigma:\operatorname{Spec}R\to S_N$. Thus the Hopf automorphism functor is the constant group scheme $\underline{S_N}$, and every $C_m$ is preserved.
\end{theorem}
\par}

\begin{proof}
First suppose $N\ge4$. If $\theta$ is a Hopf automorphism over $R$, the coaction with coefficients $\theta(u_{ij})$ has degree at most $1$ on every residue field by Proposition~\ref{form:field}. By Proposition~\ref{form:residue}, $\theta(C_1)\subset C_1$, and equality follows by applying the inverse. On the abelianization it induces an automorphism of the constant group, hence a locally constant family of automorphisms of $S_N$. This last assertion follows by tracking the images of its finitely many sections, each taking values in a finite disjoint union of copies of the base.

On each field fiber the dual automorphism of $D_1$ permutes the evaluations $P_g$ according to that group automorphism. Lemma~\ref{form:trans} shows that it permutes transpositions. To recall why this forces an inner automorphism, represent transpositions by edges of the complete graph. Noncommuting distinct transpositions are edges with a common vertex. A pairwise intersecting collection of edges with at least $3$ members is contained in a star or a triangle. For $N\ge5$ the stars are exactly the collections of $N-1$ pairwise intersecting distinct edges. At $N=4$ the triangles also have size $3$ but generate a subgroup of order $6$, whereas a star generates $S_4$. Thus the automorphism permutes the stars, and their intersections determine each edge. Since transpositions generate $S_N$, the automorphism is conjugation by a unique permutation.

Consequently, on each nonempty clopen piece of the base where the automorphism of $S_N$ is constant it agrees with the pullback from a relabeling. Explicitly, $u_{ij}\to u_{\sigma(i),\sigma(j)}$ acts on evaluations by $g\to\sigma^{-1}g\sigma$. By the injection of Lemma~\ref{form:ab}, agreement on the abelianization implies agreement on $C_1$ and hence on the generating matrix. Uniqueness follows from the trivial center of $S_N$.

At $N=3$ the algebra $R(S_3^+)$ is commutative for every $R$. Put $a=u_{11},b=u_{22},c=u_{33}$. Then
$$ab=a-au_{32}=ac,\qquad ac=c-u_{21}c=bc,\qquad bc=b-bu_{13}=ba$$
by row and column orthogonality and the row and column sums. Any $2$ entries in distinct rows and columns can be moved to the positions of $a,b$ by independent row and column permutations of the relations. Hence all entries commute. Every automorphism of $S_3$ permutes its $3$ transpositions and all $6$ permutations of these are realized by conjugation. This gives the result also in degree $3$.
\end{proof}

For $N=1,2$ the Hopf automorphism functor is trivial because the corresponding ordinary groups have trivial automorphism groups. In degree $2$ the classification by rank $2$ \'etale algebras would lose faithfulness.

The program \texttt{forms\_check.py} computes the span of the permutation matrices and the ranks of the ideals $(I-P_g)D_1$ directly. At $N=6$ the following $2$ rows record these dimensions, with the last $3$ columns indexed by the number of disjoint transpositions.
$$
\begin{array}{|c|c|ccc|}\hline
\text{characteristic} &\dim D_1&1&2&3\\ \hline
2&26&5&10&11\\
3&26&5&10&15\\ \hline
\end{array}
$$
This explains why the rank test still separates the $2$ exceptional classes after reduction modulo $2$.

We now pass from automorphisms to arbitrary maps. We use the convention that a map $R(S_M^+)\to R(S_N^+)$ gives an action on $M$ points. Thus $N$ refers to the group acting. Write $v$ for the image of the fundamental magic matrix of size $M$. A natural block means a copy of the $N$ by $N$ matrix $u$, with an ordering of the block specified. A fixed point contributes a $1$ by $1$ identity block.

{\samepage
\begin{theorem}\label{form:blocks}
For $N\ge5$ and $M\ge1$ the Hopf maps $R(S_M^+)\to R(S_N^+)$ are exactly the locally constant choices of a disjoint union of natural blocks and fixed points on the $M$ labels. The same description holds for $N=4$ whenever $v$ has word degree at most $1$.
\end{theorem}
\par}

\begin{proof}
For $N\ge5$ the bound on the degree follows from Propositions~\ref{form:five} and \ref{form:residue}. Restrict to the classical group $S_N$. Each of its elements gives a permutation of the $M$ points locally on an open and closed decomposition, by the idempotent relations. Since $S_N$ is finite, take a common decomposition on which the entire classical action is constant. By Lemma~\ref{form:starsupport} on a field fiber, this action has precisely the indicated shape on every nonempty piece. An identification of a natural orbit with the standard $N$ points is unique, since a permutation commuting with the whole of $S_N$ is trivial.

The proposed block matrix is magic and satisfies the coproduct and counit identities. It has degree at most $1$ and agrees classically with the given one. By Lemma~\ref{form:ab} the coefficients are equal. Conversely these matrices give Hopf maps by universality, and the maps glue over the decomposition.
\end{proof}

For instance, over a connected nonzero ring every endomorphism at $N\ge5$ is either an automorphism or the counit followed by the unit. More generally the set of maps is represented by a constant finite scheme of rank
$$\sum_{0\le r\le[M/N]}\frac{M!}{r!(M-rN)!}$$
Indeed, order $rN$ distinct labels, cut the list into $r$ blocks and forget the order of the blocks. Keep the order within each block. For $r>0$ the map is surjective, since the entries of just one such block generate the target.

The restriction on $N$ is sharp. To describe what happens at $N=4$, label the points by $V=\mathbb Z_2^2$. Over a ring where $2$ is a unit we can pass from the $4$ point masses to the $4$ functions
$$e_i(j)=(-1)^{i_1j_2+i_2j_1},\qquad i,j\in V$$
They satisfy $e_i e_j=e_{i+j}$. In this basis $u$ becomes $1\oplus w$, with $w$ of size $3$, since the coaction preserves the unit and trace. The transformed coefficients have degrees $(i,j)$ for the left and right translations by $V$. More precisely these translations multiply $w_{ij}$ by the characters $e_i$ and $e_j$, respectively. We first explain the elementary change of product behind the $4$-point description in~\cite{four}. For quantum permutation algebras obtained by twisting linear algebraic groups over $\mathbb C$, see~\cite{BBN}.

Put $\omega(i,j)=(-1)^{i_2j_1}$. On an algebra graded by $V$ change the product of homogeneous elements of degrees $i,j$ to $x\circ y=\omega(i,j)xy$. On a Hopf algebra $B$ with restriction to the functions on $V$ use the grading from the $2$ translations and put
$$x\circ y=\omega(i,k)\omega(j,l)xy,\qquad x\in B_{ij},\quad y\in B_{kl}$$
Here $B_{ij}$ denotes the simultaneous character space. The gradings give direct sums by the character projections since $4$ is invertible. The operation is associative by multiplicativity of each sign in both indices, and applying it twice gives the initial product.

To check the Hopf rules, $\Delta B_{ij}\subset\bigoplus_s B_{is}\otimes B_{sj}$ by coassociativity and $\varepsilon$ vanishes for $i\ne j$. Thus the $2$ signs for the middle indices in a coproduct cancel. The new antipode on $B_{ij}$ is $\omega(i,i)\omega(j,j)S$, since $S$ reverses the indices. Indeed the extra factor in the right antipode identity is $\omega(i,j)\omega(j,j)$, equal to one on the diagonal, and likewise on the left. Restriction to $V$ is unchanged since only diagonal degrees contribute. If an algebra has a right coaction and its grading is induced by this restriction, its part of degree $j$ coacts into the sum of components of degrees $i$ and $(i,j)$. Changing both products preserves multiplicativity by the same cancellation. These rules apply to arbitrary coefficient rings with $2$ invertible.

{\samepage
\begin{lemma}\label{form:four}
With this change of product the function algebra of the $4$ points becomes $M_2(R)$, and $R(S_4^+)$ becomes the algebra of scalar-invariant regular functions on $GL_2$. The coaction becomes conjugation on matrices.
\end{lemma}
\par}

\begin{proof}
Write
$$D=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad J=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad P_i=D^{i_1}J^{i_2}$$
Then $P_iP_j=\omega(i,j)P_{i+j}$ and the $P_i$ are a basis, giving the first assertion by $e_i\to P_i$. Conjugation by $P_j$ acts on $P_i$ by $e_i(j)$. Thus conjugation gives an action of $V$ despite the signs in the product. The sum of the $4$ coordinates becomes $2Tr$ in this matrix basis.

Let $B$ be the coordinate algebra of scalar-invariant functions, with scalar invariance understood after all base changes. For a variable matrix $g$ of determinant $\delta$, it consists of sums of fractions with homogeneous numerator of degree $2m$ and denominator $\delta^m$. Indeed these are precisely the functions of weight zero for scalar multiplication. It is a Hopf algebra, with the coproduct induced by matrix multiplication. Use conjugation to write
$$gP_jg^{-1}=\sum_i P_i w_{ij}(g)$$
where we include the trivial row and column at index $0$. Restriction along $j\to P_j$ on scalar-invariant functions gives a Hopf map to the functions on $V$. The coefficient functions have exactly the bidegrees above. Changing both products turns the action into a coaction on $R^4$ preserving its sum. Thus the coefficient matrix in point masses is magic. Indeed the row relations and the column sums give a left inverse by transposition, which equals the antipode inverse, so applying the antipode gives the column relations.

By universality we have a map from $R(S_4^+)$ to $B$ with its changed product. It respects restriction to $V$. Changing the products on both sides once more gives a map from the changed $R(S_4^+)$ to the ordinary $B$. We check that it is an isomorphism by counting coefficients in each degree.

In matrix units the coefficients of conjugation are $g_{ij}(g^{-1})_{kl}$. Thus their span contains every quadratic monomial in the entries divided by $\delta$, since the entries of the adjugate are the original variables up to signs and permutation. Products of $m$ such coefficients span all the fractions with denominator $\delta^m$ above. The sign changes on homogeneous words preserve the word spaces. The image of $C_m$ therefore has free rank
$$\binom{2m+3}{3}=\frac{(m+1)(2m+1)(2m+3)}3$$
since multiplication by $\delta$ is injective even over a ring with zero divisors, by its leading monomial. This is the rank of $C_m$ from Lemma~\ref{form:wordlemma}. A surjection of finite free modules of equal rank is an isomorphism. Taking the union proves the lemma.
\end{proof}

The advantage of the matrix picture is that the diagonal and unipotent matrices suffice to determine an action. To control lifts in odd characteristic we work over rings. An action of $GL_2$ here is given by regular functions and is tested on invertible matrices over every extension ring.

{\samepage
\begin{lemma}\label{form:matrixpower}
Suppose $2$ is invertible in $R$. Let $GL_2$ act on $M_2(R)$ by algebra automorphisms, with the scalars acting trivially and $D,J$ acting by their usual conjugations. On an open and closed decomposition of the base the action has the form
$$X\to (P_i g^{[d]}P_i^{-1})X(P_i g^{[d]}P_i^{-1})^{-1}$$
where $g^{[d]}=(g_{ab}^d)$ and either $d=1$, or $d=p^a$ for an odd prime $p$, $a\ge1$, with $pR=0$ on this piece.
\end{lemma}
\par}

\begin{proof}
Call the action $\beta$. The diagonal torus $T(t)={diag}(t,1)$ commutes with $D$, so it preserves the diagonal algebra, the fixed algebra for conjugation by $D$. It fixes each diagonal matrix unit. Indeed its action there has idempotent coefficients in $R[t,t^{-1}]$, constant on each field fiber and hence equal to their values at $1$. For the last implication, an idempotent differing from $0$ or $1$ by a nilpotent is that same element. A Laurent polynomial vanishing over every residue field has nilpotent coefficients and is nilpotent.

It follows that $E_{12}$ is multiplied by a unit $f(t)$ and $E_{21}$ by its inverse. Expanding $f(st)=f(s)f(t)$ shows that the coefficients of $f$ are orthogonal idempotents of sum $1$. Thus locally on an open and closed decomposition $f(t)=t^d$ for an integer $d$. At $-1$ the action is the one given by $D$, hence $d$ is odd. Changing the matrix basis by $J$ replaces $d$ by $-d$ and preserves both required conjugations. Take $d>0$.

For $U(x)=I+xE_{12}$ we have $T(t)U(x)T(t)^{-1}=U(tx)$. The weights on $M_2$ are $0,d,-d$. Comparing powers of $t$ in the action of $U(tx)$ shows that the image of $E_{12}$ is $E_{12}$, and that of $E_{11}$ is $E_{11}-c x^d E_{12}$ for some $c\in R$. Indeed an entry from weight $a$ to weight $b$ must have polynomial degree $b-a$, and the constant entries are given by $U(0)$. These images determine the automorphism. Composing with the inverse of conjugation by $U(cx^d)$ fixes both diagonal units and $E_{12}$, hence also $E_{21}$ by multiplication. Thus $\beta(U(x))$ is conjugation by $U(cx^d)$. Since $J$ is prescribed, the same formula holds for $L(x)=I+xE_{21}$.

Now $U(1)L(-1)U(1)=DJ$. Comparing the conjugations gives
$$U(c)L(-c)U(c)=\begin{pmatrix}1-c^2&2c-c^3\\-c&1-c^2\end{pmatrix}$$
equal to $DJ$ up to a scalar unit, since the centralizer of the matrix units consists of scalars. Hence $c^2=1$. The idempotents $(1\pm c)/2$ separate the $2$ signs. A conjugation in the target by $D$ removes the minus sign.

The group law for $U$ now gives the polynomial identity $(x+y)^d=x^d+y^d$. For $d>1$ all intermediate binomial coefficients must vanish in $R$. Their gcd is $p$ for $d$ a prime power $p^a$, and $1$ otherwise. Indeed, modulo any prime $p$ write $d=p^a m$ with $p\nmid m$. In $(1+x^{p^a})^m$ the coefficient of $x^{p^a}$ excludes $m>1$. For $d=p^a$ the coefficient $\binom{d}{p^{a-1}}$ has valuation one, by factoring off $p$ and using $(1+x)^{d-1}=(1+x^d)/(1+x)$ modulo $p$. This proves the alternatives on every nonempty piece.

Scalar matrices and $T,U,L$ determine the regular action. Indeed Gaussian elimination gives such a product when the upper left entry of the variable matrix is invertible. Localization at this variable is injective, so the identities hold everywhere. Undoing the conjugations gives $P_i$ up to a scalar, as claimed.
\end{proof}

In characteristic $p$ the map $g\to g^{[p]}$ on $PGL_2$ is the relative Frobenius map, identifying the target by the model over $\mathbb F_p$. For $d=p^a$ over a ring killed by the odd prime $p$, write $u^{(d)}$ for the matrix obtained by replacing $w$ by $(w_{ij}^d)$ in the character basis and going back to the point masses. The power is taken on each coefficient in that basis. Taking powers of the original magic entries would just give $u$ again.

{\samepage
\begin{theorem}\label{form:fourpower}
For any commutative ring $R$ the Hopf maps $R(S_M^+)\to R(S_4^+)$ are exactly the locally constant block choices in Theorem~\ref{form:blocks}, with the following additional freedom. On a piece killed by an odd prime $p$ each natural block may independently be replaced by $u^{(p^a)}$ with $a\ge1$. Each such block has exact word degree $p^a$ on any nonzero base of characteristic $p$.
\end{theorem}
\par}

\begin{proof}
The locus where the coaction has degree at most $1$ is open and closed by Proposition~\ref{form:locus}. On its complement $2$ is invertible, since no fiber there can have characteristic $2$ by Proposition~\ref{form:five}. As before take pieces on which the classical action is fixed. By Lemma~\ref{form:starsupport} the underlying set has singleton and natural orbits. At this stage we know this decomposition only for the classical restriction.

Change the products as in Lemma~\ref{form:four}. The algebra of the $M$ points becomes a product of scalar factors and copies of $M_2(R)$, one per natural orbit. Indeed the orbit indicators have degree $0$ for $V$ and products between orbits vanish. We now have a regular $GL_2$ action preserving each factor. To check this last assertion, the central idempotents of the factors are fixed over each field fiber, since the coordinate ring of $GL_2$ there is a domain and the action is the identity at the unit. The same holds over $R$ by the idempotent argument in Lemma~\ref{form:matrixpower}, clearing powers of the determinant. Thus the original coaction is also block diagonal, since the linear maps are unchanged. On each matrix block restriction to $V$ gives conjugation by $P_j$ for $j\in V$, by the chosen classical labeling.

Apply Lemma~\ref{form:matrixpower} and refine the open and closed pieces for the finitely many blocks. Conjugation by $P_i$ multiplies each basis vector $P_j$ by a sign. Moreover the regular functions $w_{jk}(g)$ for conjugation have coefficients in the image of $\mathbb Z[1/2]$. Thus $w_{jk}(g^{[d]})=w_{jk}(g)^d$ in the cases of the lemma. Returning to the original product can only introduce further signs since
$$w_{jk}^{\circ d}=\big(\omega(j,j)\omega(k,k)\big)^{\binom d2} w_{jk}^d$$
for $j,k\ne0$. All signs multiplying the ordinary $w_{jk}^d$ must be positive. Indeed, classically the action in the chosen labeling is the natural one. Linear permutations of $V$ induce all permutations of the $3$ nontrivial characters, so each entry in question takes the value $1$ on some such permutation.

Conversely ordinary conjugation by $g^{[d]}$ gives a regular action on the matrix block with the prescribed restriction to $V$, since $d$ is odd. Changing the products back gives a magic corepresentation. In the character basis its entries are $w_{jk}^d$ up to the signs $s_js_k$, where $s_j=\omega(j,j)^{\binom d2}$. These signs can be removed by a translation of the $4$ points. Indeed the sign patterns $(e_j(i))_{j\ne0}$ for $i\in V$ give all patterns of product $1$, and multiplying all $s_j$ by the same sign does not change $s_js_k$. This constructs the required block.

Finally restrict to the $2$ swaps used in Proposition~\ref{form:swapdegree}. With the points ordered along the pairs, the character basis consists up to ordering of the rows of the $4$ by $4$ Walsh matrix. On the span of the $2$ characters changing sign within each pair the diagonal entries are $(a+b)/2$, with $a=1-2p_1$, $b=1-2p_2$ for the $2$ swap indicators $p_1,p_2$. The $d$th power contains each alternating word of length $d$ in $a,b$ with coefficient $2^{-d}$. In the indicator basis the leading coefficients are therefore $(-1)^d$. This proves exact degree, since the upper bound follows from the definition.
\end{proof}

The distinction between rigidity and lifting is especially visible if we keep the coefficient ring variable. Fix $M\ge4$ and write $b_r=M!/(r!(M-4r)!)$. This counts the choices with $r$ ordered blocks, forgetting the order among the blocks themselves.

{\samepage
\begin{corollary}
The scheme of Hopf maps from the algebra of $S_M^+$ to that of $S_4^+$ is the disjoint union of $\sum_r b_r$ copies of $\operatorname{Spec}\mathbb Z$ and the following schemes over odd primes $p$. For each $r\ge1$ and $a\ge1$ there are
$$b_r\big((a+1)^r-a^r\big)$$
copies of $\operatorname{Spec}\mathbb F_p$ for the maps of exact word degree $p^a$, with $4r\le M$. $2$ maps agreeing modulo a nilpotent ideal are equal, but a map modulo the ideal need not lift.
\end{corollary}
\par}

\begin{proof}
For a fixed arrangement of $r$ blocks we can assign to each an exponent from $0$ to $a$. To obtain degree $p^a$ we must use $a$ at least once, which gives the formula. Distinct orders within each block give distinct classical actions, and a change of the exponent on even one block changes the degree detected there. Conversely, on a nonempty piece carrying a positive exponent only one prime can vanish.

An $R$-point of the stated disjoint union amounts to the corresponding open and closed decomposition of $\operatorname{Spec}R$, with the additional condition $p=0$ on each piece mapping to $\operatorname{Spec}\mathbb F_p$. Only finitely many pieces can be nonempty by quasi-compactness. This is precisely Theorem~\ref{form:fourpower}, compatibly with any change of rings. Reduction modulo a nilpotent ideal preserves the underlying space of the spectrum, giving uniqueness of a lift. But the degree $p$ block over $\mathbb F_p$, completed by fixed points, has no lift to $\mathbb Z_{p^2}$. The latter ring is connected and is not killed by $p$.
\end{proof}

For $M=4$ the components over $\mathbb Z$ consist of the trivial map and the $24$ relabelings. Over each odd prime there are $24$ more points in every degree $p,p^2,p^3,\ldots$. Exactly one in each such degree induces the identity on the classical quotient. None is an automorphism, by Theorem~\ref{form:rigidbody}. The program \texttt{powered\_blocks.py} tests the block identities on the full algebra of $S_4^+$.

Why does the exception occur only at $N=4$? Take a field $F$ of odd characteristic $p$. For $N\ge4$ with $N=4\ (p)$ the categories of finite dimensional comodules of $F(S_4^+)$ and $F(S_N^+)$ are monoidally equivalent by~\cite{mod}. The equivalence takes the natural algebra $F^4$ to $F^N$, matching the maps of noncrossing partitions, in particular the unit and multiplication. We can apply the same equivalence to the $4$ points with the coaction $u^{(d)}$, for $d=p^a$. What becomes of the point algebra?

We first compare the $2$ coactions at $N=4$. Write $A_4$ for the ordinary $4$ points and $B_4$ for the same algebra with coaction $u^{(d)}$. We put them in the diagonal corners of a single algebra. The off-diagonal corners keep track of the sizes of the matrix blocks under the equivalence.

{\samepage
\begin{lemma}\label{form:corners}
There is an $S_4^+$-comodule algebra $C$ with complementary invariant idempotents $e,f$ such that
$$eCe\simeq A_4,\qquad fCf\simeq B_4,\qquad (fCe)(eCf)=fCf$$
where the isomorphisms respect the coactions and the last product denotes the span of products.
\end{lemma}
\par}

\begin{proof}
Put $r=(d-1)/2$. For a variable $g\in GL_2$ consider the representation
$$g\to\begin{pmatrix}g&0\\0&\det(g)^{-r}g^{[d]}\end{pmatrix}$$
where $g^{[d]}$ is the entrywise $d$th power. A scalar matrix $zI_2$ acts by $z$ on both summands since $d-2r=1$. Thus conjugation on $M_4(F)$ gives an action of $PGL_2$. The diagonal corners carry conjugation by $g$ and $g^{[d]}$, respectively. Products of the off-diagonal corners span each diagonal corner, by the matrix unit relations.

Change the products by the signs of Lemma~\ref{form:four}. The projections $e,f$ onto the summands are invariant, hence of degree $0$ for the Klein group. The corners remain the same vector spaces, and products of homogeneous elements change only by signs. In particular the spanning assertion persists. The first corner gives $A_4$ by Lemma~\ref{form:four}. The second gives $B_4$ up to the translation of the $4$ points in the proof of Theorem~\ref{form:fourpower}, since the determinant factor cancels in conjugation.
\end{proof}

Recall the polynomials $T_0=2$, $T_1=x$, $T_{j+1}=xT_j-T_{j-1}$. Ordinary dimensions are integers, even though the equivalence uses the equality of $N$ and $4$ in $F$.

{\samepage
\begin{theorem}\label{form:transport}
Let $F$ have odd characteristic $p$, let $N\ge4$ satisfy $N=4\ (p)$, and put $d=p^a$, $a\ge1$. The action of $S_4^+$ given by $u^{(d)}$ transports to an action of $S_N^+$ on an algebra $B$ of the form
$$B\simeq M_w(F)^N,\qquad Nw^2=2+T_d(N-2)$$
where the power denotes a direct product. As a comodule $B=F1\oplus L_d$. In particular the invariant algebra is $F1$, the word degree is $d$, and $B$ is commutative exactly for $N=4$. For $N>4$ the classical subgroup $S_N$ permutes the factors naturally, but the center is not stable under $S_N^+$.
\end{theorem}
\par}

\begin{proof}
Apply the equivalence of~\cite{mod}, taking the identity at $N=4$. Each corner in Lemma~\ref{form:corners} is the image of an equivariant projection. An exact tensor equivalence preserves these images and the surjectivity of the product map $fCe\otimes eCf\to fCf$.

Write the transported corners as
$$A=eCe=F^N,\qquad B=fCf,\qquad Y=fCe,\qquad Z=eCf$$
using the same letters for the transported $C,e,f$. Left multiplication gives an isomorphism
$$B\to End_A(Y)$$
where $Y$ is a right $A$-module. Indeed write $1_B=\sum_j y_j z_j$ with $y_j\in Y$, $z_j\in Z$. An element annihilating $Y$ annihilates this sum. Conversely for $T\in End_A(Y)$ the element $\sum_j T(y_j)z_j$ acts by $T$, since $z_j y\in A$ for $y\in Y$.

The point masses $e_i$ in $A$ give $Y=\bigoplus_i Ye_i$. Restricting the coaction to $S_N$ gives isomorphisms $Ye_i\to Ye_{\sigma(i)}$ for $\sigma\in S_N$. Thus these spaces have a common dimension $w$, and their endomorphism algebras give the asserted factors with the natural permutation action.

To compute $w$, first work with $B_4$. Every permutation of $\mathbb Z_2^2$ is affine, so it acts by a signed permutation in the character basis. Since $d$ is odd the classical action is unchanged. The constants split off since $4$ is invertible. The subspace of coordinate sum zero is invariant since the matrix is magic. It is simple even for $S_4$. A nonzero vector in it has unequal coordinates, so interchanging these coordinates and subtracting gives a nonzero multiple of a difference of point masses. The permutations of that difference span the complement.

Let $P(t)$ be the class of $B_4$ in Proposition~\ref{form:triangular}. By triangularity the degree of the class of any nonzero comodule is its word degree. Thus $\deg P=d$ by Theorem~\ref{form:fourpower}. The $2$ swaps give $2$ doublets, as is already seen on the classical subgroup generated by $(12),(34)$. As in the proof of Proposition~\ref{form:five}, their nontrivial grades are the $2$ alternating words of the same odd length $j$. Indeed interchanging the generators of the dihedral group fixes the restricted class and exchanges these words. Hence
$$P(2+x)=2+T_j(x)$$
and comparison of degrees gives $j=d$. The equivalence is exact, preserves simple objects and takes the fundamental class to the fundamental class. It therefore preserves the polynomial $P$ and its degree. This gives $B=F1\oplus L_d$ and $\dim B=P(N)=2+T_d(N-2)$.

Finally $T_d(2)=2$, while $T_d(x)>x$ for $x>2$ and $d>1$ by the recursion. Thus $w=1$ exactly at $N=4$. Otherwise the center strictly contains $F1$ and is strictly smaller than $B$. Stability would give a proper nonzero subcomodule of the simple quotient $B/F1$.
\end{proof}

The action preserves the regular trace of $B$. Indeed, if $v$ is its coefficient matrix, left multiplication intertwines the coaction on $B$ with $T\to v(T\otimes1)S(v)$ on $End_F(B)$ by multiplicativity. Since $S^2=id$, applying $S$ to the antipode identity gives
$$\sum_i v_{ia}S(v_{bi})=\delta_{ab}$$
Thus the ordinary trace on $End_F(B)$ is invariant and so is its restriction to left multiplications. This gives a morphism $S_N^+\to G^+(B)$ to the quantum automorphism group preserving this trace.

For $d=3$ we have $2+T_3(N-2)=N(N-3)^2$. Thus in characteristic $3$ the first examples are
$$F^4,\qquad M_4(F)^7,\qquad M_7(F)^{10}$$
of dimensions $4$, $112$ and $490$.

The pairing on $K_d$ has rank $\dim L_d$. Indeed $D_de_d$ identifies with $K_d$ by Proposition~\ref{form:ideal}. Its largest proper submodule consists of the vectors killed by $J_d$, by the simple quotient argument of Proposition~\ref{form:triangular}. The common kernel of the $xy^t$ on $K_d$, for $x,y\in K_d$, is the radical of the pairing. The program \texttt{first\_layers.py} gives ranks $3$, $111$ and $489$ in the $3$ examples.

\section{Descent of the maps and forms}

Throughout this section $N\ge3$. An fpqc form of $R(S_N^+)$ is a Hopf algebra which becomes isomorphic to it over a faithfully flat extension of $R$.

The rigidity theorem identifies the changes of coordinates in a splitting of a form. For a finite \'etale $R$-algebra $A$ of rank $N$ write $G_A=G^+(A)$ for its quantum automorphism group preserving the regular trace $Tr_{A/R}(a)=Tr(L_a)$. In the split case $G^+(R^N)=S_N^+$. The regular trace is the sum of the $N$ coordinates, so no division by $N$ is needed.

{\samepage
\begin{theorem}\label{form:descbody}
To a finite \'etale $R$-algebra $A$ of rank $N$ associate the Hopf algebra $R(G_A)$ obtained by descending $R(S_N^+)$ along an ordered splitting of $A$. This gives an equivalence between the groupoids of such algebras and of fpqc forms of $R(S_N^+)$, compatible with arbitrary base change.
\end{theorem}
\par}

\begin{proof}
Let $A$ be finite \'etale of constant rank $N$. Its scheme of ordered splittings is finite \'etale surjective over the base. Indeed in the $N$-fold fiber product of $\operatorname{Spec}A$ remove the pairwise diagonals, which are open and closed. Each geometric fiber consists of all orderings of the $N$ points. This cover trivializes $A$. A change of ordered splitting is a locally constant permutation, and relabeling rows and columns simultaneously preserves the magic relations and all Hopf operations. Descent for modules and their structure maps~\cite{SGA1} gives $R(G_A)$. More explicitly, a change of coordinates $P_\sigma$ on the split space transports the universal coaction on functions by the Hopf map $u\to P_\sigma^{-1}uP_\sigma$, so the coaction descends too.

Conversely, choose a faithfully flat splitting algebra $R'$ of a given form. Its descent datum over $R'\otimes_R R'$ is a permutation by Theorem~\ref{form:rigidbody} applied to that ring. By uniqueness, the cocycle identity on the triple overlap is exactly the permutation cocycle identity. Use this datum on $(R')^N$. Faithfully flat descent~\cite{SGA1} gives a finite locally free algebra $A$. It is \'etale since $\Omega_{A/R}$ vanishes after faithfully flat base change and hence over $R$. Its associated Hopf algebra realizes the original descent datum. Over a common splitting cover, an isomorphism of $2$ Hopf forms likewise gives a unique permutation identifying the $2$ descent data. It therefore descends to a unique isomorphism of the \'etale algebras. All constructions commute with change of base.
\end{proof}

The coaction $\alpha:A\to A\otimes_R R(G_A)$ also characterizes $R(G_A)$ without a choice of splitting.

{\samepage
\begin{proposition}
The coordinate algebra $R(G_A)$ is universal among Hopf algebras coacting on $A$ and preserving multiplication, unit and regular trace $Tr_{A/R}$. Precisely, any such coaction by $B$ is induced by a unique Hopf morphism $R(G_A)\to B$.
\end{proposition}
\par}

\begin{proof}
Work on a splitting cover and write $v$ for the coefficient matrix of the coaction. Multiplicativity gives $v_{ij}v_{ik}=\delta_{jk}v_{ij}$ and the unit gives row sums one. Trace invariance gives column sums one. Together these yield $v^tv=I$. The antipode gives a $2$-sided inverse to $v$, so $S(v_{ij})=v_{ji}$. Applying it to the row relations gives column orthogonality. Thus the matrix is magic, and conversely a magic matrix has the stated properties. Uniqueness descends the morphism.
\end{proof}

Theorem~\ref{form:descbody} identifies automorphisms after every base change, including passage to the dual numbers.

{\samepage
\begin{corollary}
For $N\ge3$ and each $A$, the automorphism scheme of $R(G_A)$ is the finite \'etale scheme $\underline{{Aut}}(A)$. All Hopf automorphisms of $R(G_A)$ over $R/I$, for a nilpotent ideal $I\subset R$, lift uniquely to Hopf automorphisms over $R$. Every $R$-linear map $d:R(G_A)\to R(G_A)$ that is simultaneously an algebra derivation and a coalgebra coderivation vanishes.
\end{corollary}
\par}

\begin{proof}
The first assertion follows by full faithfulness after all base changes, and the lifting property follows from formal \'etaleness. For the last claim $1+\varepsilon d$ over $R[\varepsilon]/(\varepsilon^2)$ is a bialgebra automorphism with inverse $1-\varepsilon d$. The derivation and coderivation identities give $d(1)=0$ and $\varepsilon d=0$, the latter by applying $\varepsilon\otimes\varepsilon$. Bialgebra maps between Hopf algebras respect antipodes. The unique lift of the identity is the identity.
\end{proof}

The same equivalence reduces the extension problem at a prime to ramification of the point algebra.

{\samepage
\begin{corollary}
Over a Dedekind domain $R$ a generic Hopf form extends to an fpqc form of $R(S_N^+)$ precisely when its finite \'etale algebra is unramified at every closed point.
\end{corollary}
\par}

\begin{proof}
Let $R$ be a Dedekind domain with fraction field $F$, and $A$ a finite \'etale $F$-algebra. Unramified means that in each field factor, above every nonzero prime, the ramification indices are one and the residue extensions are separable. The integral closure $B$ of $R$ in $A$ is finite. Indeed, choose an $F$-basis of integral elements by clearing denominators. Its trace-dual lattice contains $B$ by integrality of traces, and $R$ is Noetherian. Thus $B$ is also finite projective, being torsion free. The DVR criterion~\cite{SGA1} says exactly that $B$ is \'etale when the specified unramified condition holds. Equivalently, the closed fibers are then products of separable fields. Conversely, any finite \'etale model over $R$ is normal and is therefore the full integral closure. The equivalence already proved now gives the criterion for Hopf forms, with uniqueness up to unique isomorphism when the generic identification is fixed. This concerns models which are fpqc forms of $R(S_N^+)$. It does not classify arbitrary Hopf orders.
\end{proof}

At $N=6$ in characteristic $2$ a transposition gives $\dim(I-P_g)D_1=5$. A product of $3$ disjoint transpositions gives $11$, since its kernel is spanned by the $3$ pair sums, all in $Z$, and hence $\dim TZ=2$ in the notation of Lemma~\ref{form:trans}. The dimension test separates them despite the failure of a semisimple argument. In mixed characteristic take the ring $R=\mathbf Z_2$ of $2$-adic integers and $A=R^4\times R[z]/(z^2+z+1)$. This is \'etale of rank $6$, and the corresponding form has nonsplit special fiber since the quadratic factor is irreducible modulo $2$. Replacing the generic quadratic factor by $\mathbb Q_2(\sqrt{2})$ gives a ramified extension by Eisenstein's criterion, hence no extension as an fpqc form over $R$.

{\samepage
\begin{example}
Over a finite field $F=\mathbb F_q$ the forms in rank $N\ge3$ are indexed by the partitions of $N$. If $N=\sum_j j m_j$, take
$$A=\prod_{j:m_j>0}(\mathbb F_{q^j})^{m_j}$$
The field factors of degree $j$ are permuted freely among themselves, and on each we can choose a power of the Frobenius map independently. Thus the group of $F$-rational Hopf automorphisms of $F(G_A)$ has order $\prod_j j^{m_j}m_j!$. In particular the split algebra and a field of degree $N$ give automorphism groups of orders $N!$ and $N$, although their geometric automorphism groups agree.
\end{example}
\par}

We can now ask for all Hopf maps between $2$ forms. There is a distinction between the points of a block and the blocks themselves. The latter can be permuted under descent even if the group acting is split. For example, take $A=R^N$ and a quadratic \'etale algebra $T$. After splitting $T$ we have $2$ natural blocks in $A\otimes T$. Over the original ring we can still act on the first factor, without selecting either of the $2$ blocks.

{\samepage
\begin{theorem}\label{form:descentmaps}
Let $A,B$ be finite \'etale $R$-algebras of ranks $N\ge4$ and $M\ge3$. Put $G=G^+(A)$ and $H=G^+(B)$. At $N\ge5$ a Hopf map $R(H)\to R(G)$ amounts to finite \'etale algebras $U,T$ and an isomorphism
$$B\simeq U\times(A\otimes_R T)$$
up to isomorphisms of $U,T$ respecting the displayed identification and acting trivially on the $A$ factor. The ranks may vary locally and we allow empty factors. The map is surjective exactly when $T$ has positive rank everywhere. The functor of maps is represented by a finite \'etale scheme over $R$.\par\nobreak
At $N=4$ the same description of maps holds if we equip $\operatorname{Spec}T$ with a locally constant positive integer $d$, preserved by the isomorphisms. Where $d\ne1$, it must be a power of an odd prime $p$ and $p$ must vanish on that piece. The map is surjective exactly when the part of $T$ labeled $1$ has positive rank everywhere.
\end{theorem}
\par}

\begin{proof}
First split $A,B$. A map partitions the $M$ points into fixed points and ordered natural blocks. Each block comes with an identification with the $N$ labels of the acting group. The collection of blocks itself is unordered. At $N=4$ the additional number on each block is its degree, by Theorem~\ref{form:fourpower}. In particular the classical action and these degrees give unique data.

A relabeling of the $M$ points transports the blocks and the fixed points. A relabeling of the $N$ points changes the identification of every block by the same permutation. This rule holds also for the exceptional powers. Indeed $S_4$ is the group of affine permutations of $\mathbb Z_2^2$, since these already give $4\cdot6=24$ permutations. In the character basis they act by signed permutation matrices, and entrywise odd powers commute with conjugation by such matrices. The classical restriction of a powered block is the usual action, so the label identification is still unique.

On the overlap of a common splitting cover we can thus descend the set of fixed points and the set of blocks separately. Their function algebras give $U,T$. The union of the moving points becomes the product of the $N$-point space and the space of blocks, which gives the tensor product of functions. The degree on the blocks descends as well, since it determines a decomposition into open and closed pieces. Conversely splitting these data gives the required matrices, compatible on the overlap by the relabeling rules. The maps descend and the indicated identifications exhaust the ambiguity.

For $N\ge5$ surjectivity can be tested after splitting. For $N=4$ a powered block need not generate the target. On a geometric fiber where every moving block has degree greater than one, all degrees are multiples of the same prime $p$. Their coefficients belong to the image of the degree $p$ endomorphism. This image is proper. Under the change of product in Lemma~\ref{form:four} the powers become, up to signs, ordinary $p$th powers of functions. A product in the original algebra of these homogeneous generators changes only by a sign. Consequently all functions obtained on the matrix side have zero derivative on the diagonal torus. But conjugating $E_{12}$ by $diag(t,1)$ has coefficient $t$, of derivative $1$. If there are no moving blocks, the image consists of scalars. Conversely, if a block of degree $1$ is present on every fiber then after a common splitting and decomposition we have generating coefficients on each piece.

Finally for $N\ge5$ the constant finite scheme of block choices over a splitting cover is permuted by the descent data. Thus it descends to a finite \'etale scheme by the same argument as for the points themselves.
\end{proof}

One can see the effect of the degree labels on descent already for endomorphisms. Over a field $F$ of odd characteristic $p$, for a rank $4$ point algebra $A$ every nontrivial endomorphism of $F(G_A)$ is uniquely an automorphism followed by an iterate of the degree $p$ endomorphism. This last map descends without a choice of ordering, because the power construction commutes with every relabeling. Composition multiplies the degrees. Thus the monoid of nontrivial endomorphisms is the direct product of $Aut(A)$ and $(\mathbb N_0,+)$, using the exponent as second coordinate. The trivial map via the counit adds an absorbing element.

Here is a counting application where the twisting comes entirely from the permutation of the blocks. For a finite field $\mathbb F_q$, write $a_j,b_j$ for the numbers of degree $j$ field factors of $A,B$. For a sequence $b$ with finite support put $z(b)=\prod_j j^{b_j}b_j!$. This is the order of the automorphism group calculated above.

{\samepage
\begin{proposition}\label{form:mapcount}
Over $\mathbb F_q$, with $N\ge5$, the number of Hopf maps $\mathbb F_q(G_B)\to \mathbb F_q(G_A)$ is
$$\sum_{c:\,d(c)\le b}\frac{z(b)}{z(b-d(c))z(c)},\qquad d_j(c)=\sum_{[s,t]=j}\gcd(s,t)a_s c_t$$
where $[s,t]$ denotes the least common multiple. The sum ranges over sequences of integers $c_t\ge0$ of finite support, the inequality being componentwise. The term $c=0$ is the unique trivial map.
\end{proposition}
\par}

\begin{proof}
Let $c$ describe the field factors of $T$. On a product of cycles of lengths $s,t$, the Frobenius map has $\gcd(s,t)$ cycles of length $[s,t]$. Thus $d(c)$ describes $A\otimes T$ and $b-d(c)$ must describe $U$. For each admissible choice the number of identifications of $B$ with the product in Theorem~\ref{form:descentmaps} is $z(b)$. The changes of the $U,T$ labels act freely on these identifications, since their action on the points is faithful. Dividing by their orders gives the formula. The inequality implies $N\sum_t t c_t\le M$, so the sum is finite.
\end{proof}

For instance let $A=\mathbb F_{q^5}$. For $B=A\times A$, one natural block over $\mathbb F_q$ can be chosen in $10$ ways, and $2$ separate blocks in $25$ ways. A conjugate pair of blocks would give a single cycle of length $10$, impossible here. For $B=\mathbb F_{q^{10}}$ the opposite happens. Only a conjugate pair can move, giving $10/2=5$ surjections. Including the trivial map, the numbers in the $2$ cases are
$$1+10+25=36,\qquad 1+5=6$$
The program \texttt{blocks.py} compares the counting formula with direct enumeration of families of ordered blocks stable under the Frobenius map. It also checks the powers in the quotient by the $2$ swaps used in Theorem~\ref{form:fourpower}.

The exceptional rank need not be excluded from this count if one keeps a bound on the word degree. There is also a formula with an arbitrary finite Galois group in place of the cyclic group generated by the Frobenius map.

{\samepage
\begin{theorem}\label{form:height}
Over a field $F$ let $G$ be the Galois group of any common finite Galois splitting field for $A,B$, of ranks $N\ge4,M\ge3$. Denote their geometric point sets by $X,Y$. Let $D$ be a positive integer. Put $q=1$ unless $N=4$ in odd characteristic $p$, in which case $q=1+[\log_p D]$. Define the polynomial
$$P_{X,Y}(z)=\sum_{[T]}\frac{|Aut_G(Y)|}{|Aut_G(U_T)|\,|Aut_G(T)|} z^{|G\backslash T|}$$
Here $T$ ranges over isomorphism classes of finite $G$-sets such that $X\times T$ embeds equivariantly in $Y$, and $U_T$ is the complement up to isomorphism. Include the empty set with trivial automorphism group. The numbers of maps $F(G_B)\to F(G_A)$ of degree at most $D$ and of surjections among them are respectively
$$P_{X,Y}(q),\qquad P_{X,Y}(q)-P_{X,Y}(q-1)$$
The polynomial is independent of the common splitting field. For $N=4$ in odd characteristic the number of maps of exact degree $p^a$, $a\ge1$, equals the number of surjections of degree at most $p^a$.
\end{theorem}
\par}

\begin{proof}
In Theorem~\ref{form:descentmaps} the block set is a quotient of a stable subset of $Y$. Thus it is split over the indicated field, even if this field was chosen before the map. The same holds for the fixed points. For each $T$, cancellation of transitive orbits determines $U_T$ uniquely and $N|T|\le M$. The identifications $Y\simeq U_T\sqcup(X\times T)$ number $|Aut_G(Y)|$. The group $Aut_G(U_T)\times Aut_G(T)$ acts freely on these identifications. A labeling by the $q$ permitted degrees is constant on each orbit of $T$. Count pairs of identifications and labelings before dividing by the same free action. This proves integrality of the coefficients and the first formula. Disallowing the label $1$ removes exactly the surjections. At rank $4$ the geometric definition of degree uses the maximum of the block degrees, with the trivial action in degree $0$. Interchanging the labels $1$ and $p^a$ bijects the surjective choices with those of exact degree $p^a$. Taking the difference at consecutive powers gives the same count. Enlarging the splitting field changes none of the orbits or automorphisms, and $2$ choices have a common enlargement.
\end{proof}

For example, when $X$ consists of $4$ fixed points and $Y$ of $2$ isomorphic transitive pairs of points together with $4$ fixed points, a moving block can be supported on the fixed points. To have a transitive pair of blocks we would need $4$ transitive pairs in $Y$. Thus $P_{X,Y}(z)=1+24z$ in this case. The program \texttt{orbitcount.py} compares the orbit polynomial with a direct enumeration of stable families.

Here is a case where both the labels of the points and the set of blocks can move. Take $G=\mathbb Z_2\times\mathbb Z_2$, let $X=G$ with its regular action and let $Y=G\sqcup G$. Then $|Aut_G(Y)|=32$. There are $8$ ways to place a single invariant block. For $2$ blocks, each of the $3$ transitive sets $T$ of size $2$ gives $32/2$ choices, since $G\times T$ is the union of $2$ free orbits. A pair of fixed blocks gives another $32/2$ choices. Thus
$$P_{X,Y}(z)=1+56z+16z^2$$
and with $2$ allowed degrees we obtain $177$ maps, including $104$ surjections. The program \texttt{klein.py} checks this by acting directly on the injections from $X$ into $Y$. The program \texttt{orbit\_count\_nonabelian.py} compares the polynomial with direct counts for $S_3$ and the dihedral group $D_4$ of order $8$.

\section{Semilinear stars and Haar signatures}

Let $N\ge3$. For a commutative ring $R$ with an involutive automorphism $\theta$, a $\theta$-star is an additive $\theta$-semilinear involution which reverses multiplication, preserves the unit and coproduct and transforms the counit by $\theta$. We include $\theta=1$. We first classify stars with no positivity condition.

{\samepage
\begin{theorem}\label{form:semistar}
On $R(G_A)$ the $\theta$-stars are in natural bijection with the $\theta$-semilinear algebra involutions $\eta$ of $A$. Isomorphisms are precisely isomorphisms of the underlying \'etale algebras intertwining the involutions. If $R/R_0$ is a quadratic \'etale torsor with deck map $\theta$, the groupoid of such pairs with variable $A$ is equivalent to that of rank $N$ finite \'etale $R_0$-algebras.
\end{theorem}
\par}

\begin{proof}
Word reversal $r$ fixing the entries preserves the magic relations and the coalgebra operations and commutes with every relabeling. Thus it descends to each form, functorially in isomorphisms and compatibly with scalar extension. This is the integral version of the construction in~\cite{GL}. Composing a star with $r$ gives a semilinear Hopf algebra isomorphism, equivalently a linear Hopf algebra isomorphism from $R(G_A)\otimes_{R,\theta}R$ to $R(G_A)$. By Theorem~\ref{form:descbody} it comes from exactly one semilinear algebra isomorphism of $A$. This Hopf algebra isomorphism commutes with reversal by naturality, so the $2$ squares correspond. Reversing the steps gives the bijection, and the same naturality proves the statement on arrows. In the torsor case an involutory semilinear map is exactly a descent datum, as the double overlap is the disjoint union of the identity and deck graphs. Effective descent of finite \'etale algebras proves the last claim.
\end{proof}

For a complex cosemisimple Hopf algebra, Andruskiewitsch~\cite{andrus} proved that any $2$ compact involutions are conjugate by a Hopf automorphism. In our case every relabeling preserves the usual star. Thus on $\mathbb C(S_N^+)$ the compact star is unique.

Over $\mathbb C$ with conjugation, $\eta$ permutes the primitive idempotents by $\sigma$ and conjugates their coefficients. The corresponding star $*_\sigma$ on $\mathbb C(S_N^+)$ is given by $u_{ij}^{*_\sigma}=u_{\sigma(i),\sigma(j)}$. The conjugacy class of $\sigma$ is determined by the number $s$ of transpositions in it, leaving $f=N-2s$ fixed points. The descended real algebra of points is $\mathbb R^f\times\mathbb C^s$. For a fixed $A$ and $\theta=1$, the possible twists of reversal are indexed by elements of square one in ${Aut}_R(A)$, modulo conjugacy for isomorphism classes. A requirement that the reversal fix every coaction coefficient in an $R$-basis, when one exists, singles out the canonical reversal.

{\samepage
\begin{theorem}\label{form:signature}
Let $N\ge4$ and let $h$ be the Haar functional of $\mathbb C(S_N^+)$, normalized by $h(1)=1$. On $C_m$ the Hermitian form $(x,y)\to h(y^{*_\sigma}x)$ is nondegenerate. Define
$$P_0(t)=1,\quad P_1(t)=t-1,\qquad P_{j+1}(t)=(t-2)P_j(t)-P_{j-1}(t)\quad(j\ge1)$$
Its positive and negative indices are respectively
$$n_\pm(m)=\frac12\sum_{j=0}^m \big(P_j(N)^2\ \pm\ P_j(f)^2\big)$$
If $\sigma\ne1$, both indices divided by $\dim C_m$ tend to $1/2$.
\end{theorem}
\par}

\begin{proof}
Use the usual scalar product $\langle x,y\rangle=h(y^*x)$ with $u_{ij}^*=u_{ij}$. It is positive definite~\cite{dko}. Relabeling by $\sigma$ is a unitary involution for this product since it preserves the Haar functional by uniqueness. Its eigenspace dimensions give the indices for the twisted star.

The complex word coalgebra is the direct sum of the coefficient spaces of $r_j$ for $0\le j\le m$ by the layer proof and the fusion rule. The dimension of $r_j$ is $P_j(N)$. Its restriction to $S_N$ has character $P_j(f)$ at $\sigma$, since $A=\mathbb C^N$ has character $f$ and the same recurrence follows by restricting the fusion rule. On a matrix corepresentation the relabeling is conjugation by the matrix of the classical permutation or its inverse. Indeed, applying evaluation at $\sigma^{-1}$ and $\sigma$ to the outer factors of the iterated coproduct gives the stated relabeling on $u$, hence on all coefficients. The trace on the coefficient space of $r_j$ is thus $P_j(f)^2$. Taking half the sum and difference of dimension and trace proves the formula.

For $0\le f\le4$ the recurrence has roots on the unit circle, possibly repeated, so $P_j(f)=O(j+1)$. For $N=4$ and a nonidentity involution one has $f=0$ or $2$, in both cases $|P_j(f)|=1$, while $P_j(4)=2j+1$. For $t>4$, write $\lambda>1$ for the larger root of $z^2-(t-2)z+1$. It increases strictly with $t$ and the coefficient of $\lambda^j$ is $(t-1-\lambda^{-1})/(\lambda-\lambda^{-1})>0$. Thus for $N>4$ and $f<N$ the cumulative trace is also of lower order than the cumulative dimension. This proves the limit.
\end{proof}

There is a precise ambiguity in these signatures. For even $N$, the classes with $f=0$ and $f=2$ agree in every degree. The degree-one formula shows that no other distinct classes agree. To distinguish these $2$, pass to the abelianization with its own normalized Haar functional. In the point-mass basis its form is $1/N!$ times the permutation matrix of conjugation by $\sigma$. Its signature difference is $\#C_{S_N}(\sigma)=2^s s! f!$, by permuting and reversing the pairs and permuting the fixed points. For $N=2k\ge4$ the $2$ values have ratio $k$, as required. At $N=3$ the whole algebra is the abelianization and this test already distinguishes both stars.

For example, $\dim C_3=5428$ at $N=6$. The signature differences in order of increasing $s$ are $5428,84,4,4$. The program \texttt{forms2\_signature.py} computes the same differences from the action on the quotient of the word space by the defining relations.

\section{Compact quotients and quantum centralizers}

By a CQG algebra we mean the polynomial Hopf $*$-algebra of a compact quantum group. A universal compact quotient is a surjective Hopf $*$-map to such an algebra through which every Hopf $*$-map to a CQG algebra factors uniquely. We first show why a coaction on $\mathbb C^N$ by a CQG algebra automatically respects ordinary conjugation.

{\samepage
\begin{lemma}\label{form:automatic}
Let $v$ be a magic matrix over a complex unital $*$-algebra. Suppose $v^*Ev=E$ for a positive definite self-adjoint scalar matrix $E$, where $v^*=(v_{ji}^*)$. Then $v_{ij}^*=v_{ij}$ for all entries. In particular every algebraic coaction of a CQG algebra on $\mathbb C^N$ respects ordinary complex conjugation.
\end{lemma}
\par}

\begin{proof}
Put $w=\bar v=(v_{ij}^*)$. Both $v$ and $w$ are magic, so the transpose of each is its inverse. Thus $Ev=wE$. For $2$ magic matrices the space $\mathcal I=\{T\in M_N(\mathbb C):Tv=wT\}$ is closed under entrywise multiplication. Indeed the maps $e_i\to e_i\otimes e_i$ and $e_i\otimes e_j\to\delta_{ij}e_i$ intertwine each matrix with its tensor square in the respective directions, by column and row orthogonality. Composing them with $T\otimes T'$ in between gives the entrywise product. Moreover $T^t$ intertwines $w$ with $v$, by transposing $Tv=wT$ and using the $2$ inverse identities.

Let $b$ be the largest diagonal entry of $E$. Strict positivity of each $2\times2$ principal minor gives $|E_{ij}|<\sqrt{E_{ii}E_{jj}}\le b$ for $i\ne j$. Entrywise polynomial interpolation on the finite set of entries and zero, taking value $1$ at $b$ and zero elsewhere, gives the diagonal indicator $D$ of the maximal diagonal entries. The polynomial has zero constant term, so $D\in\mathcal I$. As $D^t=D$ and $D^2=D$, it also intertwines in the opposite direction and commutes with both matrices. Thus $(I-D)E(I-D)\in\mathcal I$. Repeat on the remaining positive definite principal block, keeping the zero rows and columns zero. The successive indicators sum to $I\in\mathcal I$, proving $v=w$.

For the last assertion a CQG algebra is cosemisimple and every finite dimensional corepresentation is unitarizable~\cite{dko}. Theorem 3.8 of~\cite{bi3} makes the coefficient matrix of the algebraic coaction magic. The first assertion now applies with an invariant positive definite scalar product. In particular, in the CQG setting the star assumption used in the deduction of~\cite{bi3} follows from the algebraic hypotheses.
\end{proof}

Let a finite group $G$ act on a set $\Omega$ of $N$ points. Write $Z_R(G,\Omega)$ for the quotient of $R(S_N^+)$ by $u_{gi,gj}=u_{ij}$ for all $g,i,j$. These relations say that each permutation matrix intertwines the coaction. The coproduct and antipode descend by reindexing. We now compute this quotient integrally.

For a finite group $W$ consider the free wreath product $W\wr_* S_m^+$. Its coordinate Hopf algebra $R(W\wr_* S_m^+)$ is given by the presentation of Bichon~\cite{formWr}. Use a magic matrix $v=(v_{ab})$ and $m$ families $(e^a_t)_{t\in W}$ of pairwise orthogonal idempotents summing to one in each family. Impose $e^a_t v_{ab}=v_{ab} e^a_t$ for all $a,b,t$. The generating magic matrix is
$$z_{(a,x),(b,y)}=e^a_{x^{-1}y}v_{ab},\qquad x,y\in W$$
Here the regular action used for the function algebra is right multiplication by the inverse. The entry at $x,y$ depends only on $x^{-1}y$, so simultaneous left translation preserves this matrix.

{\samepage
\begin{theorem}
For each conjugacy class of stabilizers occurring in $\Omega$, take a representative $H$. Let $m_H$ be the number of $G$-orbits of that type. Over every commutative ring one has a Hopf algebra isomorphism
$$Z_R(G,\Omega)\simeq \mathop{*}_{[H]}R\big((N_G(H)/H)\wr_* S_{m_H}^+\big)$$
where the product is the unital free product over $R$. The construction with fixed choices of representatives and orderings commutes with base change.
\end{theorem}
\par}

\begin{proof}
If $g$ fixes $i$ but moves $j$, $2$ entries in row $i$ coincide. They are orthogonal idempotents, so both vanish. The column argument gives $u_{ij}=0$ unless the exact stabilizers coincide. Group the indices by their stabilizers. Blocks for conjugate stabilizers are transported into each other by $G$, with the only consistency requirement on the block for $H$ being simultaneous invariance under $N_G(H)$. Conversely any such blocks uniquely produce the full matrix by transport and zero extension. Each diagonal block is magic and its coproduct uses only indices in that same block. There are no relations between blocks for distinct conjugacy classes. This proves the free product assertion once each retained block is identified.

The set of points with stabilizer exactly $H$ is a union of $m_H$ free transitive $W=N_G(H)/H$-sets. Indeed $2$ such points in one $G$-orbit are related by a normalizer element. Choose one origin per orbit, giving coordinates $(a,x)$ with left translation on $x$. The retained matrix has entries $p_{ab}(x^{-1}y)$. For fixed $a$ the family $(p_{ab}(t))_{bt}$ partitions unity into orthogonal idempotents, and likewise for fixed $b$ with indices $a,t$. Set
$$v_{ab}=\sum_t p_{ab}(t),\qquad e^a_t=\sum_b p_{ab}(t)$$
These have precisely the required relations and $e^a_tv_{ab}=v_{ab}e^a_t=p_{ab}(t)$. Conversely these products satisfy the row relations by commutation with row $a$. In a fixed column, products from different rows vanish by placing the $2$ $v$ factors next to each other. The column sum follows by summing over $t$ first. These constructions are inverse and identify generators with the matrix $z$ above. Thus the quotient coproduct, counit and antipode give $\Delta z=z\dot\otimes z$, $\varepsilon(z)=I$ and $S(z)=z^t$ on each factor. All formulas commute with base change.
\end{proof}

To impose several stars it suffices to centralize the group generated by their permutations.

{\samepage
\begin{theorem}
Let $N\ge3$. For a nonempty family of stars on $\mathbb C(S_N^+)$ given by permutations $\sigma_\alpha$ of square $1$, the simultaneous universal compact quotient is $Z_{\mathbb C}(\langle\sigma_\alpha\rangle,\{1,\ldots,N\})$ with its ordinary star. For a single $\sigma$ with $s$ transpositions and $f$ fixed points it is
$$\mathbb C(S_f^+)*\mathbb C(H_s^+)$$
with empty factors omitted. For the star $*_\sigma$ on $\mathbb C(S_N^+)$ the supremum of the norms in bounded unital $*$-representations is finite on every element exactly for $s\le1$.
\end{theorem}
\par}

\begin{proof}
The star classification follows from Theorem~\ref{form:semistar}. More generally take a nonempty family $\sigma_\alpha$ of permutations of square one. Consider Hopf maps to CQG algebras respecting every associated star, and let $G$ be generated by the $\sigma_\alpha$. By Lemma~\ref{form:automatic}, the image of $u$ has self-adjoint entries. Therefore it satisfies exactly the required invariance relations for a factorization through $Z_{\mathbb C}(G,\Omega)$ with the usual compact star. Conversely this quotient respects all these stars and is a CQG algebra. Indeed it has a generating unitary corepresentation with unitary conjugate~\cite{dko}. This proves the simultaneous universal property.

For a single involution there are only fixed points and free pairs. The fixed points give $\mathbb C(S_f^+)$. On the pairs the magic matrix must commute with the interchange of the $2$ halves. This gives $\mathbb C(H_s^+)$ by the presentation of the free hyperoctahedral group in~\cite{formBBC}.

Finally let the target merely be bounded operators on a Hilbert space. An entry connecting a fixed point to a moved point is orthogonal to its adjoint in its row or column, hence zero. If $s\le1$ the fixed block is self-adjoint and the possible $2$-point block has equal diagonal entries and equal off-diagonal entries, also self-adjoint. Thus all generators are projections, giving a uniform bound on each polynomial. In this case all such representations factor through the displayed compact quotient.

If $s\ge2$, pick $2$ pairs and list one point from each followed by their respective mates. On them take the block diagonal magic matrix ${diag}(B,\overline B)$ where the bar denotes entrywise operator adjoint and
$$
B=\begin{pmatrix}p&I-p\\ I-p&p\end{pmatrix},
\qquad p=\begin{pmatrix}1&L\\0&0\end{pmatrix}\in M_2(\mathbb C)
$$
Complete by the identity elsewhere. This satisfies the twisted star, but $\|p\|=\sqrt{1+|L|^2}$ is unbounded as $L$ varies.
\end{proof}

The universal compact quotient only concerns the polynomial Hopf category. No existence of a locally compact quantum group completion or of invariant analytic weights for the nonpositive stars is asserted.

Let us summarize the reconstruction of the point algebra for $N\ge4$. For the split algebra $A=R^N$, its class in a Grothendieck ring alone would lose extension data. Each new dual layer is generated by an idempotent. The rank of that idempotent detects the occurrence of the new simple constituent. Vanishing survives extensions and is also detected on residue fields.

The first layer also detects the relabeling of points. It injects into the classical coordinate algebra, where its dual is the linear span of permutation matrices. The dimensions of certain ideals distinguish transpositions even in characteristic $2$. This avoids a lifting argument for modular permutation representations.

Over fields the composition multiplicities determine the degree of a coaction. To deduce the same bound over $R$ one must exclude, for instance, a change of generators involving words of higher degree multiplied by square-zero coefficients. The idempotents in the dual layers do exactly this. Once the first layer has been recovered, its injection into the classical quotient makes all further choices discrete.

\begin{center}
\hypersetup{linkcolor=linkred}
\begin{tikzpicture}[font=\small,
b/.style={draw=black!65,rounded corners=2pt,align=center,inner sep=4pt,
text width=4.3cm,minimum height=1cm},
a/.style={->,thick,draw=black!70}]
\node[b] (a) at (0,0) {Complex fusion rules\\and integral word quotients};
\node[b] (b) at (0,-1.65) {Dual layers generated by\\rank-one idempotents};
\node[b] (c) at (-2.65,-3.4) {Triangular simple classes\\over any field};
\node[b] (d) at (2.65,-3.4) {Degree detected\\on residue fields};
\node[b] (e) at (0,-5.15) {Intrinsic first layer and\\classical permutations};
\node[b] (f) at (0,-6.8) {Constant automorphism\\scheme and descent};
\node[b] (g) at (-2.65,-8.55) {Stars and signatures\\of the Haar form};
\node[b] (h) at (2.65,-8.55) {Schur products and\\compact quotients};

\draw[a] (f)--(g);
\draw[a] (f)--(h);
\draw[a] (a)--(b);
\draw[a] (b)--(c);
\draw[a] (b)--(d);
\draw[a] (c)--(e);
\draw[a] (d)--(e);
\draw[a] (e)--(f);
\end{tikzpicture}
\end{center}

\section{Bilinear forms over arbitrary bases}

We now pass from $S_N^+$ to $O_N^+$ and more generally to the quantum groups preserving a nondegenerate bilinear form. It also gives a module version of the universal coaction suggested in Question 8.3 of~\cite{OB}. We allow an arbitrary anti-automorphism, which is needed for nonsymmetric bilinear forms.

Let $A$ be an Azumaya algebra of constant degree $N\ge2$ over $R$, so fpqc locally it is $M_N(R)$. Let $\tau$ be an $R$-linear algebra anti-automorphism of $A$. Write $U\in A\otimes_R T_R(A^\vee)$ for the canonical tensor of degree $1$. Define $B(A,\tau)$ by dividing the tensor algebra by the coefficients, against $A^\vee$, of
$$U^\tau U-1,\qquad UU^\tau-1,\qquad U^\tau=(\tau\otimes1)U$$
This extends the presentation of~\cite{GL}. The coproduct, counit and antipode are specified by
$$(1\otimes\Delta)U=U_{12}U_{13},\quad (1\otimes\varepsilon)U=1,\quad (1\otimes S)U=U^\tau$$
Indeed the $2$ copies of the coefficient algebra in a tensor product commute, so applying $\tau$ to the first factor of $U_{12}U_{13}$ reverses the order of the copies and gives its inverse. For the anti-multiplicative prescription of $S$ on the tensor algebra, $\tau^{-1}\otimes S$ reverses multiplication and fixes $U$ and $U^\tau$. Thus it exchanges the $2$ relations, so $S$ descends. The inverse identities give the antipode axioms on generators and hence throughout.

{\samepage
\begin{proposition}
The coaction $\alpha(x)=U(x\otimes1)$ on $A$ is universal among Hopf coactions on the underlying module commuting with all right multiplications by $A$ and preserving the $A$-valued pairing $(x,y)\to\tau(x)y$. The values of the pairing have trivial coaction.
\end{proposition}
\par}

\begin{proof}
In any candidate coaction $\rho$, put $V=\rho(1)$. Right linearity forces $\rho(x)=V(x\otimes1)$, and the coaction equations give $(1\otimes\Delta)V=V_{12}V_{13}$ and $(1\otimes\varepsilon)V=1$. Thus $V$ is invertible with inverse $(1\otimes S)V$. Pairing preservation reads
$$(\tau(x)\otimes1)V^\tau V(y\otimes1)=\tau(x)y\otimes1$$
by expanding the $2$ coactions in order. Taking $x=y=1$ gives $V^\tau=V^{-1}$. Consequently the coefficients of $V$ determine a unique Hopf map from $B(A,\tau)$, and the universal tensor satisfies these same conditions.
\end{proof}

This is a coaction on the right regular module. Requiring it also to be a unital algebra coaction would force $V=1$.

Locally, write $\tau_E(X)=E^{-1}X^tE$ with $E\in GL_N(R)$ and $B(E)=B(M_N(R),\tau_E)$. Such a presentation exists fpqc locally because a matrix algebra automorphism is locally inner. Indeed its images of diagonal matrix units split the standard module into isomorphic lines and the other matrix units transport a choice of basis of the first line. Apply this argument after composing the anti-automorphism with transposition. In these coordinates
$$u^tEu=E,\qquad uE^{-1}u^t=E^{-1}$$
Thus $B(I_N)=R(O_N^+)$. Write $F_d$ for the span of words of length at most $d$, $F_{-1}=0$. The defining relations are homogeneous modulo $2$, so the parity of the word length gives a grading.

{\samepage
\begin{lemma}\label{form:bilayers}
For $E\in GL_N(R)$, let $Q_d(E)$ be the degree $d$ part of $T_R(R^N)/(\sum E_{ij}e_i e_j)$. This module is finite projective of rank $b_d$, where
$$b_0=1,\qquad b_1=N,\qquad b_{d+1}=Nb_d-b_{d-1}$$
For $B(E)$ the coefficient map $e_I\otimes e_J\to [u_{IJ}]$ gives, compatibly with all base changes,
$$Q_d(E)\otimes Q_d(E^{-1})\simeq F_d/F_{d-1}$$
Each inclusion in the word filtration splits as a map of modules.
\end{lemma}
\par}

\begin{proof}
Work first over the universal integral domain $R_0=\mathbb Z[a_{ij},1/\det(a_{ij})]$ with its generic invertible matrix. In each algebraically closed fiber the relation tensor is a nondegenerate bilinear form on the dual space. Take a nonzero isotropic covector, which exists by considering a binary quadratic over an algebraically closed field, including characteristic $2$. Complete it to a basis of the dual, taking second a vector pairing nontrivially with the first in that order. With the corresponding generators ordered from largest to smallest, the leading word is $e_1e_2$. Its $2$ letters differ, so it has no self-overlap. Replacing it by lower words terminates in each degree. Disjoint replacements commute, which gives unique reduction by induction. The number of normal words satisfies the displayed recurrence by excluding the final pair $e_1e_2$. Thus the dimension is $b_d$ in every fiber. Over each local ring of $R_0$ lift a basis of the fiber to $b_d$ generators by Nakayama. The kernel of this free presentation has generic rank $0$ and is torsion-free, hence zero. This proves local freeness. The presentation commutes with extension of scalars, giving the result for $E$ and also $E^{-1}$.

Use $E$ universal over the same domain. In the associated graded, the $2$ orthogonality relations kill the indicated tensors in the row and column indices, so the coefficient map is surjective. Over an algebraic closure of the fraction field, Bichon's equivalence~\cite{bic} matches the fundamental object with that of $SL_q(2)$, where $q+q^{-1}=-Tr(E^t E^{-1})$. This parameter is generic. Indeed the trace is nonconstant, by specializing to the block $\left(\begin{smallmatrix}0&1\\ z&0\end{smallmatrix}\right)$ and an identity block, with trace $z+z^{-1}+N-2$. Thus $q$ is transcendental over $\mathbb Q$. The fusion rule $r_1r_j=r_{j+1}+r_{j-1}$ for $j\ge1$ shows that the new simple in degree $d$ has ordinary dimension $b_d$ in the $B(E)$ category. Its matrix coefficients give dimension $b_d^2$ in the layer, since distinct simple coefficient coalgebras are independent. The generic kernel is zero. The source is projective over a domain, hence this kernel vanishes integrally as well. Now each quotient is projective and splitting the inclusions gives an additive splitting of the entire algebra. Base change from the universal presentation gives the result for every $E$.
\end{proof}

The splittings make the $F_d$ subcoalgebras. In degree $1$ the entries of $u$ are independent even modulo scalars. The conjugation coaction $x\to U(x\otimes1)U^{-1}$ preserves multiplication, but its coefficients have even degree modulo $2$ since $U^{-1}=U^\tau$. Thus over a nonzero base they cannot generate the whole algebra. The same conclusion holds for every pair $(A,\tau)$ by passing to a splitting cover.

The new layer is again controlled by a pairing. Over a general base its values need only generate the unit ideal.

{\samepage
\begin{proposition}
For every $E$ the degree of the coaction on a comodule of finite type over the base is detected on maximal residue fields. Over any field the fundamental comodule is simple and its class freely generates the Grothendieck ring as a polynomial ring over $\mathbb Z$. Every Hopf algebra isomorphism between $2$ such algebras preserves the first layer.
\end{proposition}
\par}

\begin{proof}
Put $D_d=F_d^\vee$, $J_d=\ker(D_d\to D_{d-1})$ for $d\ge1$. On the sum of tensor powers from $0$ through $d$ the action of $D_d$ is faithful. The ideal $J_d$ acts only in degree $d$, by sums of matrices $xy^t$ where $x\in Q_d(E)^\vee$ and $y\in Q_d(E^{-1})^\vee$. We show that the ideal in $R$ generated by all $y^tx$ is $R$. It suffices to work over every algebraically closed residue field, by the projectivity and base change in Lemma~\ref{form:bilayers}.

We seek pure tensors with $y_i^t x_i\ne0$ at every position, satisfying
$$x_i^t E x_{i+1}=0,\qquad y_i^t E^{-1}y_{i+1}=0$$
Start with a pair of nonzero pairing. For $N\ge3$ the $2$ hyperplanes of choices at the next step cannot be mutually orthogonal, since each has dimension $N-1$. For $N=2$ set $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, $x_{i+1}=J E^t x_i$ and $y_{i+1}=J E^{-t}y_i$. These satisfy the $2$ constraints. Each $y_i^t x_i$ is a nonzero bilinear polynomial in the initial vectors, since both recursions are invertible. Over the infinite field one can avoid their finitely many zero sets simultaneously. This proves the pairing assertion.

Thus $J_d^2=J_d$ by multiplication of rank-one tensors. Over a field choose $a,b$ with $b^ta=1$ and put $e=ab^t$. Then $J_d=D_deD_d$, $eD_de=Fe$ over the field $F$, and $e$ has rank $1$ on the $d$th tensor power. The simple quotient argument of Proposition~\ref{form:triangular} gives one new simple in each degree, with multiplicity $1$ in that power. A comodule belongs to a filtration stage exactly when all its simple constituents do. As before this gives the polynomial Grothendieck ring. The fundamental comodule is simple because $F_1$ is the direct sum of the trivial coalgebra and the matrix coalgebra on the independent $u_{ij}$.

For the residue test, let $M$ have degree at most $d$ and smaller degree in every fiber. Locally at each maximal ideal $\mathfrak m$ we have $J_d M\subset\mathfrak m M$, hence $J_d M=J_d^2 M\subset\mathfrak m J_d M$. This finite module vanishes by Nakayama. Descend one step by duality and iterate. The open and closed locus assertions of Proposition~\ref{form:locus} also extend with the same hypotheses. Indeed the pairing ideal calculated above is the unit ideal, so locally some pairing is a unit. Rescale it to one to obtain a generating idempotent $e$ for $J_d$ locally and repeat the proof of that proposition. Finally an isomorphism over fields must take the polynomial generator to $\pm t+c$. As it represents a nontrivial simple class and $t$ is simple, the sign is positive and $c=0$. Dimensions force equality of ranks. For isomorphisms over rings apply the residue test to the transported fundamental comodule in both directions.
\end{proof}

The first layer recovers the matrix algebra and the antipode records its anti-automorphism. In the compact setting over $\mathbb C$, Wang~\cite{wan2} classified $B_u(Q)$ for $Q\bar Q$ scalar by unitary congruence up to a scalar. Here we consider Hopf algebra isomorphisms over an arbitrary base.

{\samepage
\begin{theorem}\label{form:pairbody}
For Azumaya pairs $(A,\tau)$ of degree at least $2$ the functor $(A,\tau)\to B(A,\tau)$ is fully faithful on isomorphisms and identifies the fpqc forms on both sides, compatibly with base change. The Hopf automorphism sheaf of $B(I_N)$ is the projective similitude group of the dot product.
\end{theorem}
\par}

\begin{proof}
Work fpqc locally with $2$ matrix algebras carrying $\tau_E,\tau_F$. The first layer has dual $R\times M_N(R)$, whose matrix factor is the kernel of evaluation at $1$ and is therefore preserved. Local innerness then gives the formula $u\to P^{-1}vP$ for some $P\in GL_N(R)$, where $u,v$ are the $2$ generating matrices. The antipode formula shows
$$(P^{-t}EP^{-1})^{-1} v^t(P^{-t}EP^{-1})=F^{-1}v^t F$$
Since the entries of $v$ are independent, the $2$ forms differ by a unit factor. Equivalently $E=cP^tFP$ for $c\in R^\times$. This is precisely the condition that $X\to PXP^{-1}$ carry $\tau_E$ to $\tau_F$. Conversely this condition gives a Hopf algebra isomorphism by the relations. The underlying algebra isomorphism is unique since only scalar multiples of $I$ commute with all matrix units. Equivalently the map on generators is $\lambda\to\lambda\circ f^{-1}$ for the pair isomorphism $f$. This formula descends, and local uniqueness glues the inverse correspondence over the original base.

Descent data for the Hopf algebra are therefore precisely descent data for the pair. Effective faithfully flat descent of finite projective algebras and their structure maps gives the claimed classification. With $E=I$ the automorphism sheaf is the quotient of the similitude group of the dot product by the scalar subgroup. This statement uses the sheaf quotient and does not require a global matrix representative.
\end{proof}

For the tangent space we can compute with a matrix representative over the dual numbers.

{\samepage
\begin{corollary}\label{form:tangent}
Over a field $F$ the infinitesimal Hopf automorphisms at the identity of $F(O_N^+)$ have dimension $N(N-1)/2$ in characteristic different from $2$ and $N(N+1)/2-1$ in characteristic $2$.
\end{corollary}
\par}

\begin{proof}
Over the local ring of dual numbers take $P=I+\varepsilon X$. Then $X+X^t=aI$ modulo the freedom to add a scalar matrix to $X$. When $2$ is invertible subtract $aI/2$ to obtain the unique skew-symmetric representative. In characteristic $2$ the diagonal forces $a=0$, and the answer is symmetric matrices modulo scalars.
\end{proof}

For comparison, the Hopf automorphism scheme of $F(S_N^+)$ for $N\ge3$ has zero tangent space over every field. The distinction also affects the type of a form. An alternating invertible matrix in characteristic $2$ cannot be fpqc similar to $I$, since the vanishing of the norm polynomial survives any base change. Thus the local type restriction in Theorem~\ref{form:pairbody} is essential.

The programs \texttt{integral3.py} and \texttt{first\_layers.py} check the $2$ annihilators and their pairing for binary and ternary forms over small finite fields. The first also checks the infinitesimal dimensions above. These dimensions concern variations of Hopf automorphisms. Derivations at the counit as in~\cite{series1} give a different tangent problem. For instance in characteristic $2$, the latter condition on a matrix $X$ for $F(O_N^+)$ is simply $X^t+X=0$, with no quotient by scalars.

\section{Real forms and compact quotients}
\label{form:real}

For a nonsymmetric bilinear form, word reversal changes the anti-automorphism. This affects the condition for a semilinear star.

{\samepage
\begin{theorem}\label{form:generalstar}
For an involution $\theta$ of $R$, the $\theta$-stars of $B(A,\tau)$ correspond to $\theta$-semilinear algebra automorphisms $\eta$ of $A$ with $\eta^2=1$ and $\eta\tau\eta^{-1}=\tau^{-1}$.
\end{theorem}
\par}

\begin{proof}
Reversing words, fixing each degree-one generator, gives an anti-algebra and coalgebra isomorphism $B(A,\tau)\to B(A,\tau^{-1})$. Indeed in matrix coordinates $\tau_E^{-1}=\tau_{E^t}$, and reversing the relations for $E$ gives those for $E^t$ with indices interchanged. This construction is natural and its $2$ successive applications give the identity. Composing it with a star gives a semilinear Hopf algebra isomorphism from $B(A,\tau)$ to $B(A,\tau^{-1})$. Apply Theorem~\ref{form:pairbody} after twisting the source by $\theta$. The square condition follows by naturality, or on the generators from $\lambda\to\theta\circ\lambda\circ\eta^{-1}$. This also proves the converse.
\end{proof}

To exhibit the real form in Question 8.3 of~\cite{OB}, work over $\mathbb C$, take $N=2m$, and set
$$
J_m=\begin{pmatrix}0&I_m\\-I_m&0\end{pmatrix},\quad
\eta(X)=J_m\overline XJ_m^{-1},\qquad
\bar u=J_m u J_m^{-1}
$$
Here $\bar u=(u_{ij}^*)$, so that $u^*=\bar u^t$. The fixed algebra of $\eta$ consists of the blocks $\left(\begin{smallmatrix}A&B\\-\overline B&\overline A\end{smallmatrix}\right)$, hence is $M_m(\mathbb H)$. Transpose commutes with $\eta$ and restricts to an orthogonal involution because its complexification is transpose. The displayed formula is the star of Theorem~\ref{form:generalstar} on $\mathbb C(O_{2m}^+)$. Its characters preserving the star are exactly the complex orthogonal matrices commuting with $v\to J_m\bar v$, the quaternionic orthogonal real form. The formula agrees with the matrix description of complex Hopf stars in~\cite{bic}. We study the stronger question of a universal compact quotient.

{\samepage
\begin{theorem}
Up to Hopf $*$-algebra isomorphism every Hopf star on $\mathbb C(O_N^+)$ is $\bar u=P uP^{-1}$ for $P={diag}(I_a,-I_b)$, $a+b=N$, or $P=J_m$ when $N=2m$. The cases $ab=0$ give the usual compact star. If $ab>0$ or if $P=J_m$ with $m\ge2$, there is no universal compact quotient. For $P=J_1$ the universal compact quotient is the coordinate algebra of the circle $\mathbb T$.
\end{theorem}
\par}

\begin{proof}
By Theorem~\ref{form:generalstar}, the semilinear involution on $M_N(\mathbb C)$ is $X\to P\bar X P^{-1}$ where, after scaling, $P^tP=I$ and $P\bar P=\varepsilon I$ for $\varepsilon=\pm1$. In particular $P^*=\varepsilon P$, so $P$ is normal. Set $H=(P^* P)^{1/2}$. Then $H$ commutes with $P$ and $\bar H=H^t=H^{-1}$, by uniqueness of the positive square root and orthogonality of $P^* P$. Conjugating the semilinear map by the orthogonal change $H^{-1/2}$ replaces $P$ by $H^{-1/2}P\overline{H^{1/2}}=H^{-1}P$, both unitary and orthogonal, hence real. A real orthogonal matrix squaring to $I$ has the given diagonal form in an orthonormal basis. One squaring to $-I$ has the stated block form by choosing successive orthogonal pairs. The star on coefficients is conjugation by the inverse matrix, which gives the same displayed formula for these representatives.

If there were a universal CQG quotient, images of the entries of $u$ would be bounded uniformly over all maps to functions on finite groups, evaluated at group elements. Indeed the image corepresentation in the universal quotient is unitarizable by a single positive definite matrix~\cite{dko}, giving a fixed operator norm bound after any such evaluation. We construct order-$2$ points violating this bound.

In the indefinite case use one coordinate of each sign, with $K=J_1$ and $L={diag}(1,-1)$. For the quaternionic case use $2$ quaternionic coordinates in block order, with $K={diag}(J_1,-J_1)$ and $L={diag}(1,-1,1,-1)$. On these blocks $K^t=-K$, $K^2=-I$, $P$ anticommutes with $K$ and commutes with $L$, and $KL=-LK$. For $t\in\mathbb R$ the matrices
$$g_t=\exp(itK)L\exp(-itK) =\big(\cosh(2t)I+i\sinh(2t)K\big)L$$
extended by the identity are orthogonal involutions with $\bar g_t=P g_tP^{-1}$. They give Hopf star maps to functions on the group of order $2$, and have unbounded entries.

Finally let $P=J_1$ and let $v$ be the image of $u$ in any CQG algebra. Write $v^* Dv=D$ with $D>0$. Since $v^t=v^{-1}$ and $\bar v=PvP^{-1}$, $P^{-1}D$ commutes with $v$. This matrix is similar to $D^{1/2}P^{-1}D^{1/2}$, which multiplied by $i$ is Hermitian with one eigenvalue of each sign by congruence. Thus $v$ is diagonal in a scalar basis and its entries are linear combinations of $2$ group-like elements $g,h$. In that basis the nonsingular orthogonal form has matrix $A$ with $A_{ij}g_i g_j=A_{ij}$ for $(g_1,g_2)=(g,h)$. If $A_{12}\ne0$, then $h=g^{-1}$. Otherwise $g^2=h^2=1$. Let $T$ be the change of basis. Applying the star relation to $v=T{diag}(g,h)T^{-1}$ and using unitarity of group-like elements shows that $T^{-1}P^{-1}\bar T$ commutes with ${diag}(g,h)$ in this latter case. If $g\ne h$ that scalar matrix would be diagonal, impossible because its product with its complex conjugate is $-I$. Thus $g=h$ in this case. In every case the entries commute and $\det v=1$. A commuting orthogonal matrix of size $2$ and determinant $1$ is a rotation matrix by the explicit inverse formula. It commutes with $J_1$, so its entries are self-adjoint. Hence the map factors uniquely through the coordinate Hopf $*$-algebra $\mathbb C(SO_2)\simeq\mathbb C(\mathbb T)$ of ordinary rotations, which itself is a CQG quotient by the same formula.
\end{proof}

The order-$2$ points used in the $2$ unbounded families can be computed without evaluating exponentials. Putting $z=e^{2t}$ gives $\cosh(2t)=(z+z^{-1})/2$ and $\sinh(2t)=(z-z^{-1})/2$. The program \texttt{integral3.py} checks the resulting equations with denominators cleared.

\section{Local isomorphism of permutation forms}

Here $F$ is any global field, in arbitrary characteristic. Theorem~\ref{form:descbody} reduces local isomorphism to finite \'etale point algebras.

Choose a common finite Galois splitting field $E$ of $A,B$ with group $G$. Set $X_A=Hom_{F\text{-alg}}(A,E)$ and define $X_B$ similarly. For a subgroup $J\le G$ the mark of a finite $G$-set $X$ is $m_J(X)=|X^J|$, an integer in every characteristic. Choose a decomposition group $D_v$ above each place $v$.

{\samepage
\begin{proposition}\label{form:marks}
For $N\ge3$ the following tests apply to $F(G_A)$ and $F(G_B)$.
\begin{enumerate}
\item Global isomorphism is equivalent to equality of all marks.
\item Local isomorphism at almost all places is equivalent to equality of all cyclic marks. This implies isomorphism at every unramified place.
\item For local isomorphism everywhere, supplement the cyclic test by the marks for all $J\le D_v$ at the ramified places.
\end{enumerate}
\end{proposition}
\par}

\begin{proof}
The equivalence between finite \'etale algebras and finite Galois sets~\cite{SGA1} identifies completion with restriction to $D_v$. For any finite group the marks determine the orbit multiplicities. Indeed the mark at $J$ of $G/H$ vanishes unless $J$ is subconjugate to $H$, and the diagonal value at $J=H$ is $|N_G(H):H|$. Descend in order of subgroups up to conjugacy. This argument applies to each $D_v$ as well. Every unramified decomposition group is cyclic, and the archimedean ones are cyclic too. By the Chebotarev density theorem~\cite{Neukirch,Rosen}, the unramified places with Frobenius in a given conjugacy class $C$ of $G$ have Dirichlet density $|C|/|G|$. In particular every class occurs infinitely often. For function fields we allow places of varying degrees. This proves the assertions by Theorem~\ref{form:descbody}.
\end{proof}

Equality of cyclic marks is equality of ordinary permutation characters. This is the classical setting of linear equivalence of finite sets and Brauer relations~\cite{formBD,formWebster}. The small-rank bound and the $6$-point example are due in this form to Lin-Shinder-Zimmermann~\cite{formLSZ}. We give a short proof by minimality and parity.

{\samepage
\begin{lemma}\label{form:six}
$2$ finite $G$-sets of the same size at most $5$ and with equal cyclic marks are isomorphic.
\end{lemma}
\par}

\begin{proof}
Otherwise choose $H$ minimal by inclusion with unequal marks, restrict to $H$, and cancel common orbits. One remaining set has $t>0$ fixed points, the other none. Call them $X,Y$ respectively. Every element fixes at least $t$ points in $Y$, and the identity fixes strictly more, since $Y$ is nonempty and has no singleton orbit. Averaging shows that $Y$ has at least $t+1$ orbits. If its size is at most $5$, one orbit must have size $2$. Its stabilizer $M$ is normal of index $2$ in $H$. For each of the $2$ sets $Z$ one has $|Z^M|=|Z^H|\ (2)$ by the action of $H/M$. Minimality gives equal $M$-marks after cancellation, hence $t$ is even. There must then be at least $3$ nonsingleton orbits, a contradiction.
\end{proof}

The program \texttt{small\_sets.py} compares cyclic marks for $10$ groups through size $6$. The first failures occur at size $6$, for example for the Klein group.

We use the prime-square case of the extension construction of Guralnick-Schacher-Sonn~\cite{GSS}, keeping track of both sides of a Brauer relation.

{\samepage
\begin{lemma}\label{form:pair}
For every $m\ge2$ there are finite \'etale $F$-algebras $U_m,V_m$ of the same rank
$$R(m)=\prod_{p\mid m}(p^2+p)^{\operatorname{ord}_p(m)}$$
which are locally isomorphic everywhere and have a scalar factor at every completion. All global field factors of $U_m$ have degree $m$, and $V_m$ has a global scalar factor. Their common Galois splitting field may be chosen unramified at any prescribed finite set of finite places and disjoint from a given finite Galois extension.
\end{lemma}
\par}

\begin{proof}
For a prime $p$ use a Galois extension with group $G=\mathbb Z_p\times\mathbb Z_p$ and cyclic decomposition groups. We detail the freedom in the choice. Over $\mathbb Q$ choose $2$ prime conductors $\ell_1,\ell_2$ congruent to $1$ modulo $2p$. The degree $p$ subfield of the first cyclotomic field must split at $\ell_2$ and conversely. After $\ell_1$ is fixed, require $\ell_2$ to split in the compositum of the first subfield and $\mathbb Q(\zeta_{2p},\sqrt[p]{\ell_1})$. This ensures the $2$ conditions by the cyclotomic Frobenius formula. Both primes can avoid a finite set by Chebotarev. Their $2$ inertia groups generate the product, so every nontrivial subextension ramifies at one of the chosen places.

Over a rational function field of characteristic different from $p$, the ray class construction of~\cite{GSS} likewise chooses $2$ finite primes by complete splitting conditions in successive finite extensions. The cyclic degree $p$ fields ramify at the respective primes and each splits at the other's prime. Only the chosen finite primes ramify, and the same inertia argument applies. In characteristic $p$ take $z^p-z=f$ and $y^p-y=1/f$, where $f$ is the quotient of distinct monic irreducibles of the same large degree. At a pole of either right side its valuation is $-1$, giving total ramification, and the other equation splits by Hensel's lemma. Elsewhere both are unramified. This gives the same independence and cyclic local groups. In all cases avoid also the primes below the prescribed places and those ramified in a Galois closure of the auxiliary extension over the rational base. In positive characteristic take a separating rational subfield. The inertia argument ensures disjointness, so passage to $F$ retains the group and can only shrink the local groups.

With $H$ ranging over the $p+1$ lines, take the $G$-sets
$$X=\coprod_H G/H,\qquad Y=G/\{1\}\ \sqcup\ p(G/G)$$
Both have size $p^2+p$ and every nonidentity element has exactly $p$ fixed points on each. Thus the restrictions to each cyclic subgroup are isomorphic and have fixed points. Their \'etale algebras give $U_p,V_p$. In particular $U_p$ is the product of the degree $p$ fixed fields and $V_p$ is the degree $p^2$ extension times $F^p$. For general $m$ choose one extension for each prime factor with multiplicity, disjoint successively from the previous compositum and the auxiliary extension. Tensor the $U_p$ and the $V_p$ separately. Independence gives exactly the stated degrees for $U_m$. Tensoring the scalar factors and local isomorphisms proves the other claims.
\end{proof}

At $m=2$ the rank in the preceding lemma is $6$. This gives the exact threshold for permutation forms.

{\samepage
\begin{theorem}
Over any global field $F$, forms of $F(S_N^+)$ isomorphic at almost all places are globally isomorphic for $3\le N\le5$. For every $N\ge6$ there are distinct forms isomorphic at every place.
\end{theorem}
\par}

\begin{proof}
Combine Proposition~\ref{form:marks} and Lemma~\ref{form:six}. At rank $6$ take $U_2,V_2$. At every larger rank append the same number of scalar factors on both sides. The global numbers of scalar factors remain different, and the local isomorphisms persist. Apply Theorem~\ref{form:descbody}.
\end{proof}

Over $\mathbb Q$ a concrete pair comes from $E=\mathbb Q(\sqrt{13},\sqrt{17})$. Only $13,17$ ramify, and each splits in the other quadratic field by quadratic reciprocity. The $3$ quadratic subfields taken in product and $E\times\mathbb Q^2$ therefore give the pair. The bound concerns arbitrary \'etale algebras.

If one algebra is a field, averaging the common permutation character shows that both actions are transitive. For transitive actions of degree at most $6$ the stabilizers are conjugate by the argument of Perlis~\cite{per}, see also~\cite{formLSZ}. Thus almost-everywhere isomorphism suffices in rank $6$ as well. If one extension is Galois, its stabilizer is normal and equals the kernel of the action. The character recovers this kernel, and the other stabilizer contains it and has the same order. This proves the assertion in every rank in the Galois case.

The question changes if we ask for a surjection between forms of different ranks. Even allowing arbitrarily many natural blocks locally, the only map over the ground field can be the trivial one.

{\samepage
\begin{proposition}
Over every global field $F$, there exists a rank $6$ finite \'etale algebra $A$ such that for each $r\ge1$ there is an algebra $B$ of rank $6r$ with the following properties. At every place $v$ there is a surjection
$$F(G_B)\otimes_F F_v\to F(G_A)\otimes_F F_v$$
whose geometric action has $r$ natural blocks and no fixed points. Over $F$ every Hopf map $F(G_B)\to F(G_A)$ factors through the counit.
\end{proposition}
\par}

\begin{proof}
Use $A=V_2=E\times F^2$ and let $B$ be the product of $r$ copies of $U_2$ from Lemma~\ref{form:pair}. The extension $E/F$ has degree $4$ and all field factors of $B$ have degree $2$. Locally $B$ becomes a product of $r$ copies of $A$, giving the required map by Theorem~\ref{form:descentmaps}. But any nonempty moving part over $F$ would contribute $E\otimes_F T$ as a factor of $B$ for some nonzero finite \'etale $T$. Every field factor of this tensor product contains an isomorphic copy of $E$, so has degree divisible by $4$. This is impossible.
\end{proof}

In this example even a map moving just one block would have to exhibit a field of degree at least $4$ among the factors.

In fact the local-to-global threshold is independent of the target rank once it is at least $4$. We use the ranks of the point algebras, with $B$ on the source side.

{\samepage
\begin{theorem}\label{form:sharpmap}
Fix any global field $F$ and ranks $4\le N\le M$. The following implication holds for all finite \'etale $F$-algebras $A,B$ of ranks $N,M$, respectively, if and only if $M\le5$. If a Hopf surjection $F(G_B)\to F(G_A)$ exists at almost every place, then one exists over $F$. For every $M\ge6$ there are examples with surjections at every place moving $[M/\max(N,6)]$ blocks, but only the trivial map over $F$. All the local blocks can be taken of degree $1$. For $N\ge6$ their number is the largest permitted by the ranks.
\end{theorem}
\par}

\begin{proof}
For $M\le5$ there is room for one block only. Theorem~\ref{form:descentmaps} forces $B_v\simeq A_v\times F_v^{M-N}$ at almost all places, since a singleton block set is split. By Proposition~\ref{form:marks} and Lemma~\ref{form:six} this holds over $F$, giving a surjection.

Take $E/F$ biquadratic as in Lemma~\ref{form:pair}, and $U_2$ the product of the $3$ quadratic subfields. Put $A=E\times F^{N-4}$, $r=[M/\max(N,6)]$ and
$$B=U_2^r\times F^{M-6r}$$
with zero multiplicities omitted. Locally $U_2$ is isomorphic to $E\times F^2$, so $B_v$ contains $r$ copies of $A_v$ as factors, with $M-rN$ fixed points left over. Globally any nonempty block set would require a factor $E\otimes_F T$ for a nonzero finite \'etale $T$. Each field factor has degree at least $4$, whereas those of $B$ have degree at most $2$. This also rules out the exceptional powered blocks when $N=4$. The construction imposes the same ramification avoidance and disjointness as Lemma~\ref{form:pair}.
\end{proof}

At an unramified place with Frobenius element $g$, Theorem~\ref{form:height} gives a surjection precisely when the polynomial for $\langle g\rangle$ has positive degree. Indeed any nonempty stable family can be labeled entirely by $1$. By Chebotarev the Dirichlet density of such places is the proportion of these $g$ in $G$. The program \texttt{orbitcount.py} checks the biquadratic examples.

Which dimensions of modules occur everywhere locally? Let $\mathcal D_F(A)$ consist of the dimensions of finite dimensional unital $A$-modules, including $0$. For a product of separable fields the central idempotents split each module into vector spaces over the factors. Thus their field degrees generate $\mathcal D_F(A)$ additively. The same holds at each completion, where all global dimensions still occur.

Given a finite Galois extension $E/F$ and $d\ge1$, we can choose a separable field $L/F$ of degree $d$, disjoint from $E$, with prescribed unramified splitting types at finitely many finite places. At each place form a product of distinct monic irreducible polynomials defining the desired unramified extensions. Even repeated degrees pose no problem, since translations of a primitive element give infinitely many choices. By Hensel's lemma and Krasner's lemma this factorization into isomorphic local fields persists under sufficiently close perturbation of the coefficients. By weak approximation impose these conditions together with Eisenstein at a further finite place unramified in $E$. The polynomial remains Eisenstein over $E$ at that place. This proves irreducibility and disjointness, and one can ensure separability by adding one unramified condition if the list was empty. Degree $1$ simply gives $F$.

We can now prescribe the dimension monoids.

{\samepage
\begin{theorem}\label{form:monoidsbody}
Let $S_1,\ldots,S_k$ be nonzero additive submonoids of $\mathbb N_0$ contained in an additive submonoid $T$, with $k\ge1$. For every sufficiently large $N$ divisible by each $\gcd(S_i)$ there exist rank $N$ finite \'etale algebras $A_i$ whose Hopf forms are mutually isomorphic at every completion and for which
$$\mathcal D_F(A_i)=S_i,\qquad \bigcap_v\mathcal D_{F_v}(A_i\otimes_F F_v)=T$$
for all $i$. At finitely many prescribed nonarchimedean places we can require the local monoids to be any given $T_v\supset T$, common to all $i$.
\end{theorem}
\par}

\begin{proof}
Write $W$ for the prescribed finite places and include a new finite place $v_0$ with $T_{v_0}=T$. In any of these monoids take the least positive element $b$ and the least positive representative of each occupied class modulo $b$. They generate the monoid. The occupied classes form a subgroup of $\mathbb Z_b$, so every sufficiently large multiple of the gcd belongs to the monoid.

Take $m\ge2$ in $\bigcap_i S_i$ and use Lemma~\ref{form:pair} with splitting field $E$ unramified at $W\cup\{v_0\}$. For $d\ge1$ let $L_d$ be a field as in the observation, unramified and inert at the listed places unless a different partition is prescribed. We build $A_j$ as a product of $3$ types of blocks.
\begin{enumerate}
\item For each $i$ and each member $a$ of a finite positive generating set of $S_i$, include in $A_j$
$$
\begin{cases}
L_a\otimes V_m&j=i,\\
L_a\otimes U_m&j\ne i
\end{cases}
$$
The first option gives degrees divisible by $a$, including $a$. The other has every degree $ma\in S_j$, by disjointness. Locally the options are isomorphic.
\item For each positive generator $t$ of $T$ include a common block $L_t\otimes U_m$. Its global degrees are $mt$ and it supplies local dimension $t$ at \emph{every} place because $U_m$ has a local scalar factor.
\item For $v\in W$ and each positive generator $u$ of $T_v$, take $d\in T$ with $d-u>0$ in $T_v$, possible since $\gcd(T_v)$ divides $\gcd(T)$. Use $L_d\otimes U_m$ for all $j$, with parts $(u,d-u)$ at $v$ and $(d)$ elsewhere on the list. All global degrees are $md$.
\end{enumerate}
All tensor products here are over $F$. The global monoids are exactly $S_j$ by the first step and the membership of $m$ in every $S_j$. At each listed place every field factor of each tensor product contains one of the prescribed local fields, so its degree is a multiple of the corresponding part. All those parts belong to the required local monoid. The second and third steps supply its generators since $U_m$ has a scalar factor there. Away from the list every local monoid contains $T$ by the second step. Equality at $v_0$ therefore gives exactly the required intersection.

The common rank $N_0$ of these products is a multiple of every $\gcd(S_j)$. For every sufficiently large admissible $N$, $N-N_0$ belongs to all $S_j$. Append the common field $L_{N-N_0}$ with a single local part at each listed place. None of the prescribed monoids change. Local isomorphism is built into the construction, so Theorem~\ref{form:descbody} finishes the proof.

Finally each listed place is unramified in a common Galois closure of all the fields, since local composita of unramified extensions are unramified. Its Frobenius conjugacy class recurs with positive Dirichlet density by Chebotarev. Orbit sizes, hence all the corresponding dimension monoids, recur there as well.
\end{proof}

The same construction gives quadratic matrix equations. Choose a basis $e_1=1,\ldots,e_N$ in $A_j$ and let $c_{ab}^d$ be its multiplication constants. The equations $X_aX_b=\sum_d c_{ab}^d X_d$ with $X_1=I$ recover exactly the positive dimensions just constructed, since they are the equations for a unital representation. The algebras are commutative \'etale and mutually isomorphic at each completion, but the common dimension condition is an intersection over all places. In fact every such algebra splits at infinitely many places, so a proper $T$ cannot occur at \emph{all} places separately.

In characteristic $0$ the main character $\chi$ of $G^+(A)$ cannot distinguish these monoids. For every finite \'etale $A$ of rank $N\ge4$, extension to a splitting field gives the usual Catalan moments~\cite{banica,OB}
$$m_j=h(\chi^j)=\dim (A^{\otimes j})^{G^+(A)}=\frac1{j+1}\binom{2j}{j}$$
where $h$ is the normalized Haar functional. Indeed invariants commute with extension of fields and the Haar average projects onto them. By the fusion rule the moments are $(J^j)_{00}$ for the symmetric tridiagonal matrix $J$ with diagonal $1,2,2,\ldots$ and adjacent entries one. Thus $\det(m_{a+b})_{0\le a,b\le d}=1$, since this is the Gram determinant of the unit triangular family $e_0,Je_0,\ldots,J^de_0$. The program \texttt{integral4.py} checks the triangularity, the cyclic marks and an example with $3$ prescribed monoids.

\setlength{\parskip}{0pt}

\section{Computational checks}

\begingroup
\setlength{\parskip}{3pt}

The programs and reference outputs are available on the authors' GitHub pages (\href{https://github.com/teobanica}{teobanica} and \href{https://github.com/sapinedamo}{sapinedamo}). From the directory \texttt{code2-3-22}, run \texttt{python3 check.py} with Python 3.10 or later and assertions enabled. The program uses only the standard library and compares each output with its reference file, ignoring whitespace. The file \texttt{checks.txt} gives the expected output. The file \texttt{README.md} lists the programs and their reference files.

For Proposition~\ref{form:mapcount}, \texttt{blocks.py} tests all $42$ cycle types at $M=10$ with $N=5$ split or a field, giving $84$ cases. It acts on the $30240$ injections of the $5$ labels into the $10$ points by the Frobenius map on the target and its inverse on the source. It counts the fixed injections, disjoint pairs of fixed injections and disjoint pairs exchanged with one another. Together with the empty family these give exactly the $4$ possible terms of the formula.

For Theorem~\ref{form:height}, \texttt{orbit\_count\_nonabelian.py} compares the coefficients of $1,z,z^2$ with direct counts from the $1680$ injections of $X$ into $Y$, where $|X|=4$ and $|Y|=8$. We group injections into orbits, retaining families with disjoint images. A single fixed injection or a transitive pair contributes to the coefficient of $z$. An unordered pair of fixed injections contributes to the coefficient of $z^2$. The independent count uses subgroup marks to decompose $X\times T$ and compute the orders of the automorphism groups. For $S_3$ there are $4$ choices for $X$ and $12$ for $Y$ up to isomorphism. For $D_4$ there are $13$ and $72$. The $48+936=984$ comparisons test the polynomial for any number of labels.

For Theorems~\ref{form:height} and~\ref{form:sharpmap}, \texttt{orbitcount.py} enumerates the orbit polynomials for a split $4$-set and all $5$ involution types on an $8$-set, including the identity. It also compares fixed points and transpositions for all cyclic restrictions in the biquadratic construction for $4\le N\le24$ and $\max(N,6)\le M\le60$.

For the regular action of the Klein group in Theorem~\ref{form:height}, \texttt{klein.py} enumerates $1680$ injections. It finds $8$ invariant blocks, $48$ transitive pairs of blocks with disjoint images and $16$ unordered pairs of invariant blocks.

For Theorem~\ref{form:fourpower}, \texttt{blocks.py} works in the group ring of the $2$ free involutions. It computes $A^d+B^d$ and $A^d-B^d$ for $A=(a+b)/2$, $B=(a-b)/2$ by canceling adjacent repeats. These are the $2$ diagonal coefficients in the basis of differences within the pairs, after powering in the character basis. The table gives the odd $d\le101$ for which both expressions reduce to single group elements, running $408$ tests in all.
$$
\begin{array}{|c|c|c|}\hline
p&\text{modulo }p&\text{modulo }p^2\\ \hline
3&1,3,9,27,81&1\\
5&1,5,25&1\\
7&1,7,49&1\\
11&1,11&1\\ \hline
\end{array}
$$
This tests a necessary condition on the powered matrices in the quotient. The obstruction to arbitrary lifts uses the action on the full matrix algebra in Lemma~\ref{form:matrixpower}.

The program \texttt{powered\_blocks.py} tests the full twisted algebra. In the basis $P_i$ it computes the coefficients of $gP_jg^{-1}$ for a matrix of indeterminates. We take the $d$th powers with the signs of Theorem~\ref{form:fourpower}, return to the point basis and check every ordered row and column product. For the coproduct we use $2$ independent matrices $g,h$. The signs on the middle indices cancel, leaving the polynomial test
$$w_{ij}(gh)^d=\sum_k w_{ik}(g)^d w_{kj}(h)^d$$
after clearing the determinant denominators on both sides. For the modulus and exponent $(m,d)$ the magic and coproduct identities both hold for
$$(3,1),\ (5,1),\ (3,3),\ (3,9),\ (5,5),\ (7,7)$$
and both fail for $(5,3),(7,3),(9,3),(3,5),(7,5)$. In each of the $11$ cases some entries do not commute. The test compares polynomial coefficients modulo $m$, including when $m=9$.

For Lemma~\ref{form:trans}, \texttt{forms\_check.py} computes the dimensions of $D_1$ and $(I-P_g)D_1$ by elimination on permutation matrices for $4\le N\le7$ and $p=2,3,5,7$. At $N=6$ the $3$ nonidentity involution types give ranks $5,10,11$ in characteristic $2$ and $5,10,15$ at the $3$ odd primes.

For Theorem~\ref{form:signature}, \texttt{forms2\_signature.py} reduces the word relations modulo $1000003$ and computes the trace of each involution type on the quotient. In degrees $0$ through $3$ and ranks $4$ through $9$ all $96$ traces agree with $P_j(f)$. At $N=6$ the signature differences on $C_3$ are $5428,84,4,4$ in order of increasing number of transpositions.

For Lemma~\ref{form:bilayers}, \texttt{integral3.py} computes the $2$ annihilators and checks that their pairing is nonzero. All $10200$ tests use invertible binary forms over $\mathbb F_p$ for the $4$ primes above and degrees $1$ through $4$. The program also checks the tangent dimensions in Corollary~\ref{form:tangent} through rank $9$ and the $2$ families of order-$2$ points in Section~\ref{form:real} at $e^{2t}=2,\ldots,23$, clearing denominators.

The program \texttt{first\_layers.py} tests ternary forms. We insert the entries of $E$ and $E^{-1}$ in consecutive positions of a word, allowing all prefixes and suffixes. The resulting relation matrices $X,Y$ have $n=3^d$ columns in degree $d$. Their kernels are the $2$ annihilators.

The rank of the pairing of these kernels is
$$n-{\rm rank}(X)-{\rm rank}(Y)+{\rm rank}(XY^t)$$
by subtracting $\dim(\ker X\cap Im\,Y^t)$ from $\dim\ker X$. All $168$ invertible matrices over $\mathbb F_2$ are tested. From $150$ draws with replacement over each of $\mathbb F_3,\mathbb F_5$ we retain $88$ and $109$ invertible draws respectively, using seed $3$. In degrees $1$ to $4$ the dimensions are $3,8,21,55$ and the pairings are nonzero. For Theorem~\ref{form:transport} in characteristic $3$ the same program computes $K_3$ at $N=4,7,10$. Its dimensions are $7$, $139$ and $559$, with pairing ranks $3$, $111$ and $489$.

For Lemma~\ref{form:six}, \texttt{small\_sets.py} compares the fixed point counts of every element on all nonempty sets of size at most $6$, up to isomorphism, for the groups
$$\mathbb Z_2^2,\ S_3,\ D_4,\ A_4,\ S_4,\ S_3\times\mathbb Z_2,\ AGL(1,5),\ A_5,\ \mathbb Z_2^3,\ S_5$$
Among $585$ actions, equal counts for distinct sets occur only at size $6$, for $\mathbb Z_2^2,D_4,S_3\times\mathbb Z_2,\mathbb Z_2^3$.

For Lemma~\ref{form:pair}, \texttt{integral4.py} compares the cyclic marks on $3358$ group elements. For Theorem~\ref{form:monoidsbody} it takes $m=12$, $S_1=\langle4,6\rangle$, $S_2=\langle3\rangle$, $S_3=\langle5,7\rangle$ and $T=\langle2,3\rangle$. Splitting an extra quadratic block at one place enlarges the local monoid there to $\mathbb N_0$. The program checks all $8$ unramified splitting patterns of the $3$ prime-square pairs through dimension $500$ in this rank $13824$ example.

Finally the same program checks the Catalan moments and the unit triangularity of the family $J^je_0$ through degree $100$. The descent and existence arguments are independent of these finite calculations.

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}

\begingroup\small
\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}
\interlinepenalty=10000
\setlength{\itemsep}{6pt}
\raggedright

\bibitem{andrus} N. Andruskiewitsch, Compact involutions of semisimple quantum groups, \emph{Czechoslovak J. Phys.} \textbf{44} (1994), 963-972.

\bibitem{mod} Astra 6.3, Opus 5.5 and Lynx 2.2, Modular representation theory of quantum permutation groups, \href{https://hexagonmath.org/pdf/2612.04358}{\mbox{Hexagon 2612.04358}} (2026).

\bibitem{banica} T. Banica, Symmetries of a generic coaction, \emph{Math. Ann.} \textbf{314} (1999), 763-780.

\bibitem{four} T. Banica and J. Bichon, Quantum groups acting on 4 points, \emph{J. Reine Angew. Math.} \textbf{626} (2009), 75-114.

\bibitem{formBBC} T. Banica, J. Bichon and B. Collins, The hyperoctahedral quantum group, \emph{J. Ramanujan Math. Soc.} \textbf{22} (2007), 345-384.

\bibitem{BBN} T. Banica, J. Bichon and S. Natale, Finite quantum groups and quantum permutation groups, \emph{Adv. Math.} \textbf{229} (2012), 3320-3338.

\bibitem{series1} T. Banica and S. Pineda Montoya, Arithmetic easiness I: quantum automorphisms and derivations, preprint (2026).

\bibitem{formBD} A. Bartel and T. Dokchitser, Brauer relations in finite groups, \emph{J. Eur. Math. Soc.} \textbf{17} (2015), 2473-2512.

\bibitem{bic} J. Bichon, The representation category of the quantum group of a non-degenerate bilinear form, \emph{Comm. Algebra} \textbf{31} (2003), 4831-4851.

\bibitem{formWr} J. Bichon, Free wreath product by the quantum permutation group, \emph{Algebr. Represent. Theory} \textbf{7} (2004), 343-362.

\bibitem{bi3} J. Bichon, Algebraic quantum permutation groups, \emph{Asian-Eur. J. Math.} \textbf{1} (2008), 1-13.

\bibitem{cps} E. Cline, B. Parshall and L. Scott, Integral and graded quasi-hereditary algebras, I, \emph{J. Algebra} \textbf{131} (1990), 126-160.

\bibitem{dko} M.S. Dijkhuizen and T.H. Koornwinder, CQG algebras: a direct algebraic approach to compact quantum groups, \emph{Lett. Math. Phys.} \textbf{32} (1994), 315-330.

\bibitem{FTW} A. Freslon, F. Taipe and S. Wang, Classical actions of quantum permutation groups, \emph{J. Operator Theory} \textbf{94} (2025), 527-558.

\bibitem{GL} GPT 6.3 Astra and Teo 2.2 Lynx, Easy quantum groups over characteristic zero fields, \href{https://hexagonmath.org/pdf/2612.04210}{\mbox{Hexagon 2612.04210}} (2026).

\bibitem{SGA1} A. Grothendieck (ed.), Rev\^etements \'etales et groupe fondamental (SGA 1), Documents Math\'ematiques \textbf{3}, Soci\'et\'e Math\'ematique de France (2003).

\bibitem{GSS} R. Guralnick, M.M. Schacher and J. Sonn, Irreducible polynomials which are locally reducible everywhere, \emph{Proc. Amer. Math. Soc.} \textbf{133} (2005), 3171-3177.

\bibitem{joziak} P. J\'oziak, Remarks on Hopf images and quantum permutation groups $S_n^+$, \emph{Canad. Math. Bull.} \textbf{61} (2018), 301-317.

\bibitem{formLSZ} H.-Y. Lin, E. Shinder and S. Zimmermann, Factorization centers in dimension 2 and the Grothendieck ring of varieties, \emph{Algebr. Geom.} \textbf{10} (2023), 666-693.

\bibitem{p:mroz} C. Mrozinski, Quantum automorphism groups and $SO(3)$-deformations, \emph{J. Pure Appl. Algebra} \textbf{219} (2015), 1-32.

\bibitem{Neukirch} J. Neukirch, Algebraic Number Theory, Grundlehren Math. Wiss. \textbf{322}, Springer (1999).

\bibitem{OB} C. Opus and T. Banica, Easiness over characteristic zero fields, \href{https://hexagonmath.org/pdf/2611.00831}{\mbox{Hexagon 2611.00831}} (2026).

\bibitem{per} R. Perlis, On the equation $\zeta_K(s)=\zeta_{K'}(s)$, \emph{J. Number Theory} \textbf{9} (1977), 342-360.

\bibitem{Rosen} M. Rosen, Number Theory in Function Fields, Grad. Texts in Math. \textbf{210}, Springer (2002).

\bibitem{wan} S. Wang, Quantum symmetry groups of finite spaces, \emph{Comm. Math. Phys.} \textbf{195} (1998), 195-211.

\bibitem{wan2} S. Wang, Structure and isomorphism classification of compact quantum groups $A_u(Q)$ and $B_u(Q)$, \emph{J. Operator Theory} \textbf{48} (2002), 573-583.

\bibitem{formWebster} B. Webster, Small linearly equivalent $G$-sets and a construction of Beaulieu, \emph{J. Algebra} \textbf{317} (2007), 306-323.

\end{thebibliography}
\endgroup
\end{document}